\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,newpxtext,newpxmath,microtype,xcolor,fancyhdr,enumitem,booktabs}
\definecolor{ink}{HTML}{243E68}
\usepackage[colorlinks,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\usepackage{needspace}
\usepackage{bookmark}
\usepackage{titlesec}
\setlist{nosep}
\allowdisplaybreaks[1]
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{2.5ex plus .6ex}{.85ex}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}
\renewcommand{\thesection}{\Roman{part}.\arabic{section}}

\newcommand{\shortpart}{}
\newcommand{\startpart}[2]{\clearpage\refstepcounter{part}\label{part-#1}%
\setcounter{section}{0}\setcounter{thm}{0}\renewcommand{\shortpart}{#2}%
\bookmark[level=0,dest=part.\arabic{part}]{\Roman{part}. #2}%
{\color{ink}\large\scshape Part \Roman{part}\par}
{\color{ink}\LARGE\bfseries #2\par}\smallskip}
\newcommand{\pp}[1]{\par\needspace{3\baselineskip}\textbf{#1.}\enspace}

\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}

\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Sz}{\mathrm{Sz}}
\newcommand{\gap}{\operatorname{gap}}

\newcommand{\en}{\mathcal E}

\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rep}{\operatorname{rep}}
\newcommand{\cls}{\mathcal C}
\newcommand{\eps}{\varepsilon}

\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\ww}{\mathfrak w}
\newcommand{\ent}{\operatorname{H}}
\newcommand{\wt}[1]{\widetilde{#1}}
\newcommand{\cl}{\operatorname{Cl}}

\newcommand{\tr}{\operatorname{tr}}
\hypersetup{pdfauthor={Yan Kaled},pdftitle={Uniform expansion in direct powers of finite simple groups},bookmarksnumbered=true}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Uniform expansion in direct powers \\[3pt]of finite simple groups\par}
\medskip
{\large\href{https://orcid.org/0000-0002-4803-1784}{Yan Kaled}\par}
\smallskip
{\small December 2026\par}
\end{center}
\begin{abstract}
Let $K$ be a nonabelian finite simple group. We construct a symmetric generating multiset for $K^m$ of size at most $C(1+\log m/\log |K|)$ with normalized spectral gap at least $1/C$, for an absolute constant $C$. This gives a uniform positive gap with $O(d)$ generators whenever $K^m$ is $d$-generated. For each $0<\delta<1$, all sufficiently large $n$ and all $d\ge 2$, we obtain a gap of at least $c\delta^7$ with exactly $d$ generators of $A_n^m$ when $m\le |A_n|^{(1-\delta)(d-1)}$. For $d\ge 2$ and sufficiently small fixed $\varepsilon>0$, we obtain matching bounds of order $dk\log k$ for the maximum of $\log \mathrm{rep}_k(G)$ over finite groups admitting a generating $d$-tuple of gap at least $\varepsilon$. Here $\mathrm{rep}_k(G)$ counts inequivalent irreducible complex representations of dimension at most $k$.
\end{abstract}
\medskip
A generating tuple in a direct power has two jobs. It must move points effectively in every factor and distinguish the factors from one another. The second condition already limits the number of copies. If two columns of a $d$-tuple coincide, the generated group projects to a diagonal subgroup on those coordinates. Thus $m\le |K|^d$. The bound above matches this obstruction up to an absolute factor in the number of generators.

\medskip
Lubotzky and Shomroni [LS, Conjecture 1.4] ask whether the gap can be independent of both $K$ and $d$. Parts I and II give our proposed answer. Theorems~\ref{full} and~\ref{alt} cover the two infinite families, and the fixed-group argument in Part I covers the sporadic groups. Part III supplies the Suzuki input for Part I. Theorem~\ref{wig} in Part II gives the application to Wigderson's question using the upper bound of Jezernik [J].
\par\medskip
The main obstacle is a representation supported on many coordinates. Expansion in each coordinate separately gives no estimate for such a representation. For alternating groups we choose permutations whose output bits lie in a common linear code. The distance of the code lets us detect a nontrivial character even when it combines information from many copies. For groups of Lie type, we use lines in finite vector spaces and elementary matrices to obtain a similar estimate.

\medskip
\par{\bfseries Organization}\smallskip

\par\hyperref[part-lie]{I\quad Groups of Lie type and fixed simple groups}\dotfill\pageref{part-lie}
\par\hyperref[part-alternating]{II\quad Alternating powers and representation growth}\dotfill\pageref{part-alternating}
\par\hyperref[part-rank-one]{III\quad Random pairs in fixed characteristic}\dotfill\pageref{part-rank-one}
\vfill
{\footnotesize\noindent\textit{MSC 2020.} 20D06.\par
\smallskip\hrule\smallskip
This work was developed with assistance from OpenAI Codex. The system helped develop the mathematical arguments, draft the manuscript, implement the numerical checks and review the results.\par}
\startpart{lie}{Groups of Lie type and fixed simple groups}
\section{The result}

A finite group $K$ may need many generators for a large direct power $K^m$. Is it possible to stay within a constant factor of the minimum number of generators and still get a spectral gap bounded away from zero? Lubotzky and Shomroni [LS, Conjecture 1.4] pose this for all nonabelian finite simple groups, with absolute constants. They also record a question of Salehi Golsefidy and Li for $\SL_2(\FF_p)$ with $p\ge5$ fixed [LS, p.~3].

\begin{thm}\label{full}
There are absolute constants $C,\epsilon>0$ with the following property. For every nonabelian finite simple group $K$ of Lie type and every $m\ge1$, there is a symmetric generating multiset $S$ of $K^m$ with
\[
          |S|\le C(1+\log_{|K|} m),\qquad \gap_{K^m}(S)\ge\epsilon .
\]
In particular if $K^m$ is $d$-generated one can take $|S|=O(d)$ with the same uniform lower bound on the gap.
\end{thm}

Indeed, $d$ generators give $m$ distinct columns in $K^d$, since identical columns confine the generated group to a diagonal. Thus $m\le |K|^d$. The cardinality in Theorem~\ref{full} is optimal up to an absolute constant. The theorem concerns existence. It does not claim that every generating multiset gives expansion.

\begin{thm}\label{sl}
For $K=\SL_2(\FF_q)$ or $\PSL_2(\FF_q)$ with $q\ge4$, and for the Suzuki simple groups $\Sz(q)$ with $q=2^{2a+1}$, $a\ge1$, the same conclusion holds in the form $|S|\le C(1+\log_q m)$ and $\gap_{K^m}(S)\ge\epsilon$.
\end{thm}

The statement for the cover $\SL_2$ answers the question recorded in [LS] with a constant uniform even in the field. The argument also gives a constant depending on $K$ for each fixed nonabelian finite simple group. Part II covers the remaining infinite family. Together with the finite list of sporadic groups this gives Conjecture 1.4 by the classification of finite simple groups.

\pp{Proof strategy}
Part III supplies the Suzuki input, drawing on the argument of [SZ]. The argument for classical groups of growing rank uses the matrix algebra estimates in Sections~I.6--I.8.

\section*{Two ways to arrange the generators}
[LS, Theorem 1.2] and [SZ, Theorem 1.1] give a bound of the form $C^{-1}d^{-\log_2 3}$ for Lie type with at most $Cd$ generators. Our initial powers have size polynomial in $q$. Our goal is to pass to arbitrary powers with a gap independent of $m$ and of the rank.

\pp{Bounded Lie rank}
For the upper triangular unipotent subgroup $U\simeq(\FF_q,+)$ inside $\SL_2$, work on $U^m\simeq\FF_q^m$. A cyclic diagonal subgroup acts on $U$ by nontrivial scalars. Select a product of cyclic groups $T$ so that its $m$ coordinate actions are distinct field-valued characters. Two lists of subgroups suffice.
\begin{enumerate}[leftmargin=1.6em,itemsep=5pt]
\item A short list of cyclic subgroups of $T$ detects every nontrivial complex character of $T$. Almost invariance under their averages gives almost invariance under every element of $T$.
\item A short list of lines $c_j\FF_q$ in the additive space detects every nonzero additive character after averaging the lines over $T$. To prove this, take a character supported on $s$ coordinates. Choose $s$ evaluations of the field-valued characters giving an invertible matrix, then translate the entire list by one uniform element of $T$. Invertibility survives. This gives a failure probability exponentially small in $s$ times the number of lines, with base $q$.
\end{enumerate}
A subgroup in either list is contained in an image of $K^q$, by grouping coordinates bearing identical parameters. A fixed number of generators therefore suffices per subgroup. Finally, boundedly many conjugates of $U$ cover the whole group.

\pp{Unbounded Lie rank}
A scalar alphabet no longer suffices. Use a product of matrix algebras with a small linear generating space. For each elementary matrix position a short list of field lines gives control of all shears with coefficient in this space. On the dual of a group of three translations, the first word detected by a functional gives it a level. A random shear into any chosen component makes it the unique lowest level with probability at least one half, outside a small exceptional set. The three disjoint possibilities force a uniform gap, even in characteristic two. A large block of translations then suffices by [GLPS]. This argument, in Sections~\ref{ring}--\ref{high}, uses the word filtration from the relative property (T) method of Kassabov [K1].

\section{Two sampling lemmas}

\begin{lem}[Cyclic subgroups]\label{cyc}
Let $T=(\ZZ/N\ZZ)^l$ with $N\ge2,\ l\ge1$. There exist $128l$ elements $w_j$ of $T$ such that every nontrivial complex character $\chi$ of $T$ is nontrivial on at least $1/16$ of the cyclic subgroups $\langle w_j\rangle$, counting repetitions.
\end{lem}
\begin{proof}
Take $J=128l$ independent uniform elements. A character of order $b>1$ has kernel of fraction $1/b$. The probability that at least $15J/16$ elements are in this kernel is at most
\[
                  \binom{J}{J/16} b^{-15J/16}
                       \le b^{-J/2}.
\]
Indeed $\binom{J}{J/16}\le(16e)^{J/16}\le 2^{3J/8}$. The number of characters of order exactly $b$ is at most $b^l$ by their values on the coordinate generators. Since $\sum_{b=2}^{\infty} b^{l-J/2}<1$, some list works.
\end{proof}

\pp{Two meanings of character}
In the next lemma the $\alpha_i$ take values in the finite field. They describe diagonal scalar actions. Complex characters are used separately when diagonalizing a unitary representation of a finite abelian group.

\begin{lem}[Additive lines]\label{line}
Let $T$ be a finite abelian group with distinct homomorphisms $\alpha_1,\ldots,\alpha_m:T\to\FF_q^\times$. Write $D(t)c=(\alpha_i(t)c_i)_{i=1}^m$. Put $J=128\lceil 1+\log_q m\rceil$. There exist vectors $c_1,\ldots,c_J\in\FF_q^m$ such that for every nonzero $\lambda\in\FF_q^m$,
\begin{equation}\label{detect}
                \Pr_{j,t}\big[\lambda\cdot D(t)c_j\ne0\big]\ge1/32.
\end{equation}
Here $j,t$ are independent uniform in $[J],T$ and the dot product is over the field.
\end{lem}
\begin{proof}
Choose the $c_j$ independently and uniformly. Fix a nonzero $\lambda$ of support $I$ of size $s$. There are $t_1,\ldots,t_s\in T$ with
\[
                   (\alpha_i(t_b))_{b\in[s],\,i\in I}
                  \quad\text{invertible over }\FF_q.
\]
Indeed distinct field-valued homomorphisms are linearly independent as functions. In a shortest nontrivial relation translate the argument, then subtract a multiple of the original relation cancelling one coefficient. A translation separating two homomorphisms gives a shorter nonzero relation, impossible.

Translating every $t_b$ by the same $u\in T$ preserves invertibility by column scaling. Thus at each \emph{fixed} $u$, the $sJ$ scalars
\[
            X_{bj}=\lambda\cdot D(u+t_b)c_j,\qquad b\in[s],\ j\in[J],
\]
are independent uniform field elements. For a given $j$ this follows by applying an invertible matrix to the $s$ independent entries of $c_j$ on $I$, including the nonzero diagonal factors $\lambda_i$. Different $j$ use independent vectors.

Now choose $u$ independently and uniformly. If the list fails \eqref{detect} for this $\lambda$, the expectation over $u$ of the fraction of nonzero $X_{bj}$ is below $1/32$. By Markov's inequality, with probability at least $1/2$ over $u$ this fraction is at most $1/16$. But for each fixed $u$, the probability of this event over the list is at most
\[
                 \binom{sJ}{sJ/16}q^{-15sJ/16}\le q^{-sJ/2}.
\]
There is no need for independent translations of the $t_b$. Thus the probability that the list fails for \emph{some} nonzero $\lambda$ is at most
\[
      2\sum_{s=1}^m \binom ms(q-1)^s q^{-sJ/2}
                     \le 2\sum_{s\ge1}(mq^{1-J/2})^s <1.
\]
This proves the assertion.
\end{proof}

\pp{Why the common translate matters}
Testing just one random element of $T$ would give only one independent scalar per $c_j$. A union bound with that estimate cannot handle all supports. The common translate converts failure on most of $T$ into failure on most of a full set of independent evaluations with probability at least one half. This supplies the factor $s$ in the exponent.

\pp{Extension fields}
A nonzero field dot product need not have nonzero trace to the prime field. We will average over all scalar multiples of each vector. For any fixed nontrivial additive character $\psi$ of $\FF_q$ one has $\E_{a\in\FF_q}\psi(a x)=\mathbf 1_{x=0}$. This is the only point at which a scalar character test is needed.

\section{From small powers to arbitrary powers}\label{power}

For a finite group $P$ and a symmetric multiset $S$, in any unitary representation $\pi$ put
\[
              \en_S(v)=\tfrac12\E_{s\in S}\|\pi(s)v-v\|^2.
\]
The normalized one-sided gap is the largest $\eta$ for which $\en_S(v)\ge\eta\|v-P_P v\|^2$ in every such representation, where $P_P$ projects onto the fixed space. This agrees with [LS, (3)--(4)] by the regular representation decomposition. For a subgroup $H$ write $P_H=\E_{h\in H}\pi(h)$. Its uniform measure gives energy $\|v-P_Hv\|^2$. If a homomorphism has image $H$, the image of an expanding multiset of gap $\eta$ controls this last energy with factor $\eta^{-1}$, by pulling back the representation.

\begin{prop}\label{prop}
Let $K$ be a finite group with $U=\{u(a):a\in\FF_q\}$ isomorphic via $u$ to the additive group of $\FF_q$. Suppose $h\in K$ has order $N\le q$, with
\[
             h u(a)h^{-1}=u(\zeta a),\qquad
                   \operatorname{ord}(\zeta)=r\ge2.
\]
Assume $K^q$ has a symmetric generating multiset of size at most $b$ and normalized gap at least $\eta>0$. Assume also that $K$ is a product of $w$ fixed conjugates of $U$. Then for every $m\ge1$ there is a symmetric generating multiset of $K^m$ with
\[
                  |S|\le C b w (1+\log_r m),\qquad
                         \gap_{K^m}(S)\ge c\eta/w^2
\]
for absolute constants $C,c>0$.
\end{prop}

\begin{proof}
Write $V=U^m$, identified with $\FF_q^m$ via $u$ applied coordinatewise. Let $l=\max(1,\lceil\log_r m\rceil)$ and $T=(\ZZ/N\ZZ)^l$. Choose $m$ distinct vectors $e_i$ with entries in $\{0,\ldots,r-1\}$ of length $l$. The homomorphism
\[
        \tau:T\longrightarrow K^m,\qquad
        t\longmapsto \big(h^{e_i\cdot t}\big)_{i=1}^m
\]
acts on $V$ by $D(t)$ of Lemma~\ref{line} with $\alpha_i(t)=\zeta^{e_i\cdot t}$. The formula makes sense since $r\mid N$. Distinctness follows by evaluating at coordinate generators. Injectivity of $\tau$ is unnecessary.

\pp{The two lists}
Apply Lemmas~\ref{cyc} and \ref{line}. In the first list use the subgroups $H_j=\tau(\langle w_j\rangle)$, and in the second use $L_j=\{u(a c_j):a\in\FF_q\}$, writing $u$ coordinatewise. Allow a trivial subgroup. Each listed subgroup is contained in the image of a homomorphism $K^q\to K^m$. For $H_j$ group the coordinates $i$ by $e_i\cdot w_j\bmod N$ and use one common copy of $K$ for each value. For $L_j$ group them by the field value $(c_j)_i$ and do the same. In each case at most $q$ copies are needed.

Use the same expanding multiset of $K^q$ for every image, with multiplicity. Repeat only the shorter list until its length is between the original longer length and twice that length. The resulting multiset $S_0$ has size $O(b(1+\log_r m))$. If $e=\en_{S_0}(v)$, each list therefore satisfies
\[
        \E_j\|v-P_{H_j}v\|^2\le3e/\eta,\qquad
        \E_j\|v-P_{L_j}v\|^2\le3e/\eta .
\]
The average for a subgroup is bounded by the one for the larger image, since its fixed space contains that of the image.

\pp{Almost invariance}
Decompose the representation of $T$ pulled back along $\tau$ into complex characters. On each nontrivial character, $I-P_{H_j}$ acts by one for at least a fraction $1/16$ of the list, by Lemma~\ref{cyc}. Thus
\[
       \|v-P_{\tau(T)}v\|^2\le48e/\eta,\qquad
       \sup_t\|\pi(\tau(t))v-v\|^2\le192e/\eta.
\]
For the conjugate $L_{j,t}=\tau(t)L_j\tau(t)^{-1}$ use
\[
   \|v-P_{L_{j,t}}v\|
      =\|(I-P_{L_j})\pi(\tau(t))^{-1}v\|
      \le\|v-P_{L_j}v\|+\|\pi(\tau(t))v-v\|.
\]
Squaring and averaging gives $\E_{j,t}\|v-P_{L_{j,t}}v\|^2\le390 e/\eta$.

Decompose now under $V$. Its characters are $x\mapsto\psi(\lambda\cdot x)$ for the fixed nontrivial additive character $\psi$ of the field and $\lambda\in\FF_q^m$. These $q^m$ characters are distinct since a nonzero dot-product functional is onto. Averaging a character over $L_{j,t}$ gives zero exactly when $\lambda\cdot D(t)c_j\ne0$, and one otherwise. By Lemma~\ref{line} every nontrivial character is detected on at least $1/32$ of the pairs. Hence
\[
                \|v-P_V v\|^2\le12480\,e/\eta.
\]

\pp{The whole group}
If $K=\prod_{\alpha=1}^w g_\alpha U g_\alpha^{-1}$ then $K^m=\prod_{\alpha=1}^w V_\alpha$ for the corresponding diagonal conjugates $V_\alpha$ of $V$. Take $S$ to be the multiset union of the same conjugates of $S_0$, and let $e_\alpha$ denote their individual energies. For each $x=\prod_\alpha x_\alpha$, $x_\alpha\in V_\alpha$, telescoping and unitarity give
\[
 \begin{split}
     \|\pi(x)v-v\|^2
       &\le w\sum_\alpha \|\pi(x_\alpha)v-v\|^2
         \le 4w\sum_\alpha\|v-P_{V_\alpha}v\|^2\\
       &\le 49920 w^2\en_S(v)/\eta .
 \end{split}
\]
Average over $x$ in $K^m$. This gives the asserted gap, which implies generation. The size follows from the list lengths.
\end{proof}

\pp{A useful variant}
The hypothesis $N\le q$ only limits the number of coordinate classes per generator. An expanding multiset of $K^{\max(q,N)}$ suffices for arbitrary $N$, with no further change. The proof also gives the displayed control of $P_V$ even if the product hypothesis on $K$ is omitted.

\pp{Why a fixed-power input suffices}
For a family of nontrivial finite perfect groups $K$, suppose that $K^M$ has a uniformly bounded generating multiset with a uniform positive gap and $M\ge q^\alpha$ for some fixed $\alpha>0$. Then the same assertion holds for $K^q$. Indeed, [LS, Theorem 1.6] applied to two equal powers replaces $M$ by $M^2$, doubles size and loses a factor at most four in the gap. Use a fixed number of iterations with $\alpha 2^j\ge1$ and project to $q$ coordinates. This is the only amplification needed for the initial power.

\section{Application to rank one}

\begin{proof}[Proof of Theorem~\ref{sl}]
First take $K=\SL_2(\FF_q)$. It is perfect for $q\ge4$. By [LS, Proposition 5.5], $K^{M}$ has a bounded expanding multiset with absolute constants for $M=(q-3)/2$ if $q$ is odd and $M=q-2$ otherwise. For $q\ge7$ this is at least $q^{1/3}$, and the finite exceptions cause no problem since the whole group is an expanding multiset in each fixed power. The last observation in Section~\ref{power} gives the required input for $K^q$.

Take
\[
       u(a)=\begin{pmatrix}1&a\\0&1\end{pmatrix},\qquad
       h=\begin{pmatrix}\gamma&0\\0&\gamma^{-1}\end{pmatrix}
\]
where $\gamma$ generates $\FF_q^\times$. Here $N=q-1$ and the multiplier is $\gamma^2$ of order $r=(q-1)/\gcd(2,q-1)\ge q^{1/3}$ for $q\ge4$.

Let $v(a)$ be the corresponding lower unipotent matrix. Its subgroup is a fixed conjugate of $U$. Every determinant-one matrix with lower left entry $c\ne0$ is $u(x)v(c)u(y)$, taking $x=(a-1)/c$ and $y=(d-1)/c$ for diagonal entries $a,d$. If $c=0$, first multiply on the left by $v(1)$ to make that entry nonzero. Hence four fixed factors suffice. Proposition~\ref{prop} gives the result. Project the constructed multiset for the projective quotient.

\pp{Suzuki groups}
Let $q=2^f$, $f\ge3$ odd, $\theta=2^{(f+1)/2}$. We use the matrices of [SZ, Definition 1.4]. With $E_{ij}$ denoting a matrix unit, take
\[
 \begin{split}
 u(a)&=I+a(E_{31}+E_{42})+a^\theta E_{41},\\
 h&=\operatorname{diag}(\gamma^{\theta+1},\gamma,
                      \gamma^{-1},\gamma^{-\theta-1})
 \end{split}
\]
for a generator $\gamma$ of $\FF_q^\times$. The three matrix units have pairwise zero products, and $a\mapsto a^\theta$ is additive. Conjugation gives multiplier $\gamma^{-\theta-2}$ since $\theta^2\equiv2\bmod(q-1)$. This multiplier has order $q-1$. A common divisor of $\theta+2$ and $q-1$ divides $4-2=2$ and is odd.

By Theorem~\ref{szmain} (see also [SZ, Theorem 1.3]) the powers with $M=\lfloor q^{1/100}\rfloor$ have bounded expanding multisets with uniform constants for all sufficiently large such $q$. For large $q$, $M\ge q^{1/200}$. Use the same amplification to reach $K^q$, again handling the finite exceptions separately. By [GPSS, Theorem 1.3] the group is a product of boundedly many fixed conjugates of $U$ since the absolute Lie rank is bounded, $|U|=q$ and $|K|=q^2(q^2+1)(q-1)<q^5$. Apply Proposition~\ref{prop}.
\end{proof}

\section{Other bounded ranks and fixed groups}

\begin{prop}\label{rank}
The conclusion of Theorem~\ref{full} holds for absolute Lie rank at most $32$, and with constants depending on $K$ for any one fixed nonabelian finite simple group.
\end{prop}
\begin{proof}
First consider one fixed finite nonabelian simple group $K$. It has an involution $h$ by the odd order theorem. By the Baer--Suzuki theorem there is a conjugate $h'$ for which $\langle h,h'\rangle$ is not a 2-group, since $O_2(K)=1$. This group is dihedral, and $hh'$ has an odd prime factor $p$ in its order. Take its cyclic subgroup $U$ of order $p$ inside $\langle hh'\rangle$. Conjugation by $h$ acts by inversion. Thus we may use $q=p$ and $r=N=2$ in Proposition~\ref{prop}. The whole group $K^p$ is an admissible starting multiset of bounded size depending on $K$. The conjugates of $U$ generate $K$ by simplicity. Repeating their list sufficiently many times covers $K$ as a fixed product, by finiteness. This gives the fixed-group assertion.

For bounded absolute Lie rank $R=32$, handle the Suzuki groups by Theorem~\ref{sl}, and the finite list at field sizes below seven by the preceding argument. For the remaining groups use the product decomposition of Liebeck, Nikolov and Shalev [LNS], as used in [LS, proof of Proposition 5.6]. Each $K$ is a product of $O_R(1)$ subgroups isomorphic to $\SL_2(\FF_q)$ or $\PSL_2(\FF_q)$. Here $|K|\le q^{O_R(1)}$ by the Lie type order formulas. Hence $1+\log_q m=O_R(1+\log_{|K|}m)$.

The same ordered product covers $K^m$ on taking powers of the subgroups. Use Theorem~\ref{sl} on each and repeat multisets until their sizes are comparable within a factor of two. Their union has the required size and gap by the telescoping estimate of Proposition~\ref{prop}, using the individual subgroup gaps to control the distances to the fixed spaces.
\end{proof}

\section{The matrix algebra and the cost of shears}\label{ring}

Let $n,m\ge1$, $q$ any prime power, and put
\[
    \mathcal R=M_n(\FF_q)^m,\qquad
    \mathcal G=\SL_{4n}(\FF_q)^m,\qquad
    L=\left\lceil\frac{\log_q m}{n^2}\right\rceil .
\]
Use $4$ by $4$ blocks over $\mathcal R$, with identity denoted by $1$ in that algebra. Write $e_{ij}(a)$ for the elementary shear with $a\in\mathcal R$ in off-diagonal block $ij$. We seek uniform control of the translation subgroup
\[
      V=\left\{\prod_{i=1}^3 e_{i4}(b_i): b_i\in\mathcal R\right\}
             \simeq(\mathcal R^3,+).
\]

\begin{lem}\label{alg}
There is an $\FF_q$-subspace $S\subseteq\mathcal R$ containing $1$ of dimension at most $L+3$ which generates $\mathcal R$ as a unital algebra.
\end{lem}
\begin{proof}
Give the $m$ coordinates distinct strings of length $L$ on the alphabet $M_n(\FF_q)$. Include in the spanning list one element per letter position, recording that letter in every coordinate. Also include $1$, the constant matrix unit $E_{11}$, and the constant cyclic permutation matrix. Their products and sums give every constant matrix since the powers of the cycle on either side of $E_{11}$ give all matrix units.

If $X$ is a letter position, the sum $\sum_{j=1}^n E_{ja}X E_{bj}$ records the $(a,b)$ entry as a scalar times $1$ in each coordinate. For any desired coordinate, each other coordinate differs from it on some such scalar list. Subtract the value at that other coordinate and divide by the resulting nonzero value at the desired one. Multiplying these normalized lists gives the idempotent of the desired coordinate. The empty product works if $m=1$. The idempotents and constant matrices give the whole algebra.
\end{proof}

\pp{A single line}
For any $a\in\mathcal R$, the subgroup $e_{ij}(\FF_q a)$ is contained in an image of $\SL_2(\FF_q)$. In each coordinate write its matrix as $P\operatorname{diag}(I_b,0)Q$ for invertible $P,Q$ and the rank $b$ in that coordinate. Act by $b$ copies of the natural two-dimensional action on matching pairs of standard basis vectors in blocks $i,j$, fixing the other vectors. The upper unipotent element with parameter $t$ now has block $t\operatorname{diag}(I_b,0)$.

Conjugate the representation in this coordinate by the block matrix with $P$ on block $i$, $Q^{-1}$ on block $j$ and identity elsewhere. Conjugation by any invertible matrix preserves the determinant. Rank zero uses the trivial action. The same source element in every coordinate gives the required homomorphism. There is a symmetric multiset of bounded size in $\SL_2(\FF_q)$ with gap bounded below absolutely, by [LS, Proposition 5.5] and projection for $q\ge4$, and by taking the whole group for $q=2,3$. Take its image for this line. The energy controls squared distance to the line's fixed space, even when the homomorphism has kernel.

\begin{lem}\label{shears}
There is a symmetric multiset $B$ in $\mathcal G$ of size at most $C(1+L)$ such that in any unitary representation,
\[
        \|v-P_{e_{ij}(S)}v\|^2\le C_0 \en_B(v)
       \qquad (1\le i,j\le4,\ i\ne j)
\]
with absolute $C,C_0$. Here $e_{ij}(S)$ denotes the additive subgroup with coefficients in $S$.
\end{lem}
\begin{proof}
Set $s=\dim_{\FF_q} S$, and take $J=128s$ independent uniform elements $a_1,\ldots,a_J$ of $S$. For each nonzero linear functional $\lambda:S\to\FF_q$ the probability that at least $15J/16$ of its evaluations vanish is at most
\[
                   \binom{J}{J/16}q^{-15J/16}\le q^{-J/2}.
\]
There are fewer than $q^s$ functionals to test. Fix a list for which every nonzero one is nonzero on at least $1/16$ of the entries.

For each ordered pair $i\ne j$, take the image multisets just constructed for its $J$ lines. Keep the same multiplicity even for a trivial image, and take the union over the twelve pairs to form $B$. Every nontrivial complex character of $e_{ij}(S)$ is $\psi\circ\lambda$ on coefficients for some nonzero field-linear functional. It is nontrivial on the full field line of at least $1/16$ of the entries. The projection inequality follows by averaging those for the lines and decomposing under $e_{ij}(S)$. All twelve pairs have equal weight. The size bound follows from $s\le L+3$.
\end{proof}

\pp{Why the full linear space matters}
A bound using a single generator at a time can lose a factor for the number of possible first letters of a word. Here one uniform coefficient in $S$ tests every nonzero field-linear functional with probability at least $1/2$, independent of $\dim S$.

\section{Three competing levels}\label{levels}

\begin{prop}\label{translation}
With $B,V$ as in Section~\ref{ring}, every unitary representation satisfies
\[
                   \|v-P_Vv\|^2\le2500 C_0 \en_B(v).
\]
\end{prop}
\begin{proof}
Use a fixed nontrivial complex additive character $\psi$ of $\FF_q$. Decompose under $V$ into characters $b\mapsto\psi(\sum_{i=1}^3\lambda_i(b_i))$, where each $\lambda_i:\mathcal R\to\FF_q$ is field-linear. These characters are distinct and exhaust the dual by counting. Let $\mu$ assign to each triple $\lambda$ the squared norm of the corresponding component of $v$. Write
\[
               x=\mu(\lambda\ne0)=\|v-P_Vv\|^2,\qquad
               D=C_0\en_B(v).
\]
There is no need to assume that $v$ is orthogonal to the $V$-fixed space.

Define the level $\nu(\lambda_i)$ as the least $b\ge0$ such that a product of $b$ elements of $S$ has nonzero evaluation under $\lambda_i$. The empty word is $1$. The level is infinite exactly for the zero functional, by Lemma~\ref{alg}. Level zero means $\lambda_i(1)\ne0$. The character is then nontrivial on $e_{i4}(\FF_q 1)$, so by Lemma~\ref{shears}
\[
                    \mu\big(\exists i:\nu(\lambda_i)=0\big)\le3D.
\]

For each $i\in\{1,2,3\}$ let $A_i$ consist of the triples for which the level at $i$ is strictly smaller than both others. Choose $a_j$ independently uniformly in $S$ for the two $j\ne i$ in $\{1,2,3\}$. The product $g=\prod_{j\ne i} e_{ji}(a_j)$ normalizes $V$. On the dual, precomposition with conjugation by $g^{-1}$ sends
\[
          \lambda_i(y)\ \longmapsto\
            \lambda_i'(y)=\lambda_i(y)-\sum_{j\ne i}\lambda_j(a_jy)
\]
and leaves the other two functionals unchanged.

Fix $\lambda\ne0$ with all levels positive. Let $b$ be the minimum level among the other two components. If $b=\infty$, then $i$ is already the unique minimum and remains so. Otherwise choose $j$ of level $b$ and write a witnessing word as $a w$ with $a\in S$ and $w$ of length $b-1$. The linear functional $u\mapsto\lambda_j(u w)$ on $S$ is nonzero. Conditioning on the other coefficient, $\lambda_i'(w)$ is uniform in $\FF_q$. Thus
\[
               \Pr_g[g\lambda\in A_i]\ \ge\ 1-1/q\ \ge\ 1/2.
\]
This bound does not depend on the initial level of the target component.

\pp{Comparison with the original measure}
Let $P_{A_i}$ project onto the sum of the $V$-character spaces indexed by $A_i$. The pushforward of $\mu$ by $g$ is the measure for $\pi(g)v$. Each factor of $g$ moves $v$ by at most $2\sqrt D$ by Lemma~\ref{shears}. The two projected norms $\|P_{A_i}\pi(g)v\|$ and $\|P_{A_i}v\|$ are each at most $\sqrt x$, since $g$ normalizes $V$ and $0\notin A_i$. Hence
\[
   |(g_*\mu)(A_i)-\mu(A_i)|
       \le 2\sqrt x\,\|\pi(g)v-v\|\le 8\sqrt{xD}.
\]
The factor $\sqrt x$ keeps the final estimate linear in the energy. Averaging and using the preceding probability bound gives
\[
          \mu(A_i)\ge \tfrac12(x-3D)-8\sqrt{xD}.
\]
The three events are disjoint subsets of $\{\lambda\ne0\}$. Their masses sum to at most $x$, so
\[
                x\le 9D+48\sqrt{xD}.
\]
This gives $x\le2500D$, including the case $D=0$.
\end{proof}

\pp{Relation to the word method}
The first word detected by a character is a standard device in proofs of relative property (T), in particular [K1]. The point here is to use whole field-linear sets of possible first letters at bounded energy cost, then compare the three disjoint strict minima. Neither the length of a witnessing word nor the size of the generating alphabet enters the estimate.

\section{Classical groups of growing rank}\label{high}

\begin{proof}[Completion of the proof of Theorem~\ref{full}]
By Proposition~\ref{rank} it suffices to consider classical simple groups $K$ of absolute rank $r\ge33$. Use the standard field parameter $q$, with natural module defined over $\FF_{q^2}$ in the unitary case. Put
\[
         n=\left\lfloor\frac{r-1}{8}\right\rfloor\ge r/16 .
\]
There is a homomorphism $\phi:\SL_{4n}(\FF_q)\to K$ injective on the subgroup $e_{14}(M_n(\FF_q))$.
\begin{itemize}[leftmargin=1.5em,itemsep=4pt]
\item In type $A$ (split), use the natural action on a subspace of dimension $4n$ and the identity on a complement.
\item In the other cases, take dual totally isotropic subspaces in $4n$ hyperbolic pairs. The Witt index in the unitary case is $\lfloor(r+1)/2\rfloor$ and in the symplectic and orthogonal cases it is at least $r-1$. Use $A$ on one side, $A^{-T}$ on the other, and the identity on the orthogonal complement. For the unitary form the entries are in the fixed field. For the orthogonal form the hyperbolic quadratic form $x^Ty$ is preserved in all characteristics.
\end{itemize}
The source is perfect, so the image in the isometry group belongs to its derived subgroup, in particular to $\Omega$ in the orthogonal case. Pass to the projective simple group. A nonidentity element of the indicated shear subgroup is nonscalar, so the restriction is injective.

Write $U$ for its image. The natural dimension is at most $2r+2$, so
\[
    |K|\le q^{2(2r+2)^2}\le q^{18r^2},\qquad
    |U|=q^{n^2}\ge |K|^{1/(18\cdot256)} .
\]
By [GLPS, Theorem 1.3], $K$ is a product of $w$ fixed conjugates of $U$ for an absolute $w$. This is the only use of a large-subset product theorem in the growing-rank argument.

Map $B$ of Lemma~\ref{shears} into $K^m$ using $\phi$ in each coordinate. In any representation of $K^m$ use Proposition~\ref{translation} on the pullback. Since $U^m\subseteq\phi^m(V)$,
\[
                 \|v-P_{U^m}v\|^2\le2500 C_0\en_{\phi^m(B)}(v).
\]
Take the multiset union of the $w$ indicated diagonal conjugates of $\phi^m(B)$. The telescoping argument of Proposition~\ref{prop} gives a gap at least $1/(5000 C_0 w^2)$. Its size is
\[
    O\left(1+\frac{\log_q m}{n^2}\right)
                 =O\big(1+\log_{|K|}m\big).
\]
All constants are absolute. This proves the theorem.
\end{proof}

\section{Perfect central extensions}

\begin{prop}\label{lift}
If $H$ is finite and perfect and $H\to Q$ is a central extension, a symmetric multiset of $Q$ of gap $\eta>0$ lifts, with at most twice the size, to one in $H$ of gap at least $\eta/4$.
\end{prop}
\begin{proof}
Choose one lift of each occurrence and include its inverse with equal weight. For a nontrivial irreducible representation $\rho$ of $H$ of dimension $a$, perfectness gives $a\ge2$. The conjugation representation on $\operatorname{End}(\mathbb C^a)$ factors through $Q$ since the central kernel acts by scalars. Its fixed space is the scalar matrices by Schur's lemma. For any unit vector $v$ the rank-one projector $vv^*$ has squared Hilbert--Schmidt distance $1-1/a\ge1/2$ to this space. Its squared displacement under conjugation by $\rho(h)$ equals $2(1-|\langle\rho(h)v,v\rangle|^2)\le 2\|\rho(h)v-v\|^2$. The quotient gap now gives $2\en_{\rm lifts}(v)\ge \eta/2$. Apply this in every nontrivial irreducible representation.
\end{proof}

In particular the bounds apply to perfect central covers of the powers in Theorem~\ref{full}, measured in terms of the simple quotient and the exponent $m$. If the cover is $d$-generated, the projected group is also $d$-generated, so the size bound $O(d)$ follows.

\section*{Sources and checks}

[LS] A.~Lubotzky and Y.~Shomroni, \href{https://arxiv.org/pdf/2611.21492\#page=3}{\emph{Expansion in powers of simple groups of Lie type}}. See in particular Conjecture 1.4, the question following Theorem 1.3, Theorem 1.6 and \href{https://arxiv.org/pdf/2611.21492\#page=18}{Proposition 5.5}. We use the wording of the $\SL_2$ question recorded on page 3. Our reference for the result of Salehi Golsefidy and Li is [LS, Theorem~1.3].

[SZ] A.~Lubotzky and Y.~Shomroni, \href{https://hexagonmath.org/pdf/2611.00943v1\#page=2}{\emph{Expansion in powers of Suzuki groups}}, Hexagon 2611.00943v1. The \href{https://hexagonmath.org/2611.00943v1}{work page} identifies the text as primarily AI-generated without human verification. 

[GPSS] N.~Gill, L.~Pyber, I.~Short and E.~Szab\'o, \href{https://arxiv.org/pdf/1111.3497\#page=2}{\emph{On the product decomposition conjecture for finite simple groups}}, Theorem 1.3.

[LNS] M.~W.~Liebeck, N.~Nikolov and A.~Shalev, \href{https://wwwf.imperial.ac.uk/~mwl/SL2PROD.PDF\#page=2}{\emph{Groups of Lie type as products of $\SL_2$ subgroups}}, J.~Algebra 326 (2011), 201--207. See also the \href{https://arxiv.org/pdf/2611.21492\#page=19}{bounded-rank application in [LS]}.

For the fixed-group observation we use Feit and Thompson's odd order theorem and the \href{https://site.uvm.edu/rfoote/files/2024/01/Burnside-Baer-Suzuki-Thompson.pdf\#page=3}{Baer--Suzuki theorem}.

[K1] M.~Kassabov, \href{https://arxiv.org/pdf/math/0502237\#page=16}{\emph{Universal lattices and unbounded rank expanders}}, in particular the word filtration of characters. See also M.~Ershov and A.~Jaikin-Zapirain, \href{https://arxiv.org/abs/0809.4095}{\emph{Property (T) for noncommutative universal lattices}}. The relative estimate needed here is proved in full above.

[GLPS] N.~Gill, N.~Lifshitz, L.~Pyber and E.~Szab\'o, \href{https://arxiv.org/pdf/2408.07800\#page=2}{\emph{Initiating the proof of the Liebeck--Nikolov--Shalev conjecture}}, Theorem 1.3. We use the fixed sequence of conjugating elements in the statement.

\pp{Finite checks}
The four ancillary scripts use the standard library of Python 3.10 or later. For example, run \texttt{python3 anc/check-powers.py} from the source directory. Run the other scripts in the same way.
\texttt{check-powers.py} checks detection on small cyclic products and additive modules, inversion of the translated evaluation matrices, the unipotent product, the Suzuki conjugation formulas and the scalar tail bounds. \texttt{check-lie.py} tests the three levels and matrix construction in small algebras. The proof for arbitrary parameters is analytic.

\startpart{alternating}{Alternating powers and representation growth}
\section{Results and questions}

Jezernik [J, Question 1.12] asks whether $A_n^{f(n)}$ can be a sequence of expanders for $f(n)\ge |A_n|^\delta$ with fixed $\delta>0$, where $A_n=\Alt(n)$. Lubotzky and Shomroni [LS, Conjecture 1.4] ask for a uniform gap on every $d$-generated power of a nonabelian finite simple group at a cost of $O(d)$ generators. We treat the alternating groups in the following two theorems.

\begin{thm}\label{alt}
There are absolute constants $C,\eta>0$ such that, for every $n\ge5$ and $m\ge1$, there is a symmetric generating multiset of $A_n^m$ of size at most
\[
                  C(1+\log_{|A_n|}m)
\]
and normalized spectral gap at least $\eta$.
\end{thm}
This is optimal up to a constant. A generating $d$-tuple gives $m$ distinct columns of length $d$ over $A_n$, so $m\le |A_n|^d$. In particular one may take $m=|A_n|$ with bounded degree. With exactly $d$ generators, one can approach the generation threshold in the exponent.

\begin{thm}\label{fixed}
There is an absolute $c>0$ with the following property. For every $0<\delta<1$, every $n\ge n_0(\delta)$ and every integer $d\ge2$, the group $A_n^m$ has a generating $d$-tuple of normalized gap at least $c\delta^7$ whenever
\[
                         1\le m\le |A_n|^{(1-\delta)(d-1)} .
\]
Tuples allow repetitions and correspond to degree $2d$ after symmetrization.
\end{thm}

\pp{Consequence}
In Wigderson's question on finite groups, the largest possible logarithm of the number of irreducible complex representations of dimension at most $k$ has order $d k\log k$ for every $d\ge2$ at a sufficiently small absolute positive gap. As the required gap tends to zero, the leading coefficient approaches the one in Jezernik's upper bound. See Section~\ref{growth}.

\pp{Proof strategy}
The proof uses Kassabov's expanders of single alternating groups as its expansion input. It requires no expansion assumption on growing powers.

Wang [W, Section~3] obtains simultaneous control of alternating factors of different degrees, allowing up to $\exp((\log n)^A)$ copies at each degree for fixed $A$. For a single degree, Theorem~\ref{alt} allows $|A_n|$ copies with bounded degree and an absolute gap.

\section{Strategy and normalization}

A permutation of $N$ points carries order $N\log N$ bits. We need most of this capacity to distinguish the $m$ factors. Our generators use permutations whose binary output digits belong to a common linear code. The distance of that code makes one randomly selected input and generator useful with constant probability even when the test is a linear combination over many factors.

We identify disjoint blocks of four points with the vector space $\FF_2^2$ and translate within each block. A character of this abelian subgroup in the full power is an array. Its rows are indexed by blocks, its columns by the $m$ factors. A polynomial in output bits detects a row by pairing with the row across columns. Its least possible degree gives a level.

\pp{Why two rows}
A permutation that acts only on a small fraction $\alpha$ of the rows can lower the minimum level with probability of order $\alpha$. When it does this, the sum of the affected rows stays fixed, so at least two rows have the new minimum. After an ordinary random permutation of all rows, the probability that all minimizing rows lie in the designated fraction and at least two minimize is at most $\alpha^2$. Almost invariance would force these probabilities to be close. Their difference bounds the mass outside the zero character.

\pp{Conventions}
For any tuple $S$ in a finite group $G$ and any unitary representation $\pi$, put
\[
    \en_S(v)=\frac1{2|S|}\sum_{s\in S}\|\pi(s)v-v\|^2,
    \qquad P_H=\frac1{|H|}\sum_{h\in H}\pi(h)
\]
for any subgroup $H$. The projection $P_H$ has image the $H$-fixed space. We use the one-sided normalized gap, the largest $\eta$ such that
\[
               \en_S(v)\ge\eta\|v-P_Gv\|^2
\]
in every representation. It suffices to check nontrivial irreducible representations. This is the gap of the symmetrized normalized adjacency operator by decomposition of the regular representation. Appending inverse copies leaves the energy unchanged. Repetitions count. In particular, the convention for an arbitrary $d$-tuple agrees with [J].

\section{Many permutations in one binary code}\label{code}
For $N=2^s$ identify $[N]$ with $\FF_2^s$ by any fixed bijection. All $\log_2$ in the construction are base two.

\begin{lem}\label{packing}
Let $s\ge8$ and $H\ge1$ be integers. There is a binary linear code $\mathcal D\subseteq\FF_2^{HN}$ of minimum nonzero weight at least $HN/16$, and a collection of at least $2^{HNs/4}$ distinct lists
\[
                 (\sigma_1,\ldots,\sigma_H)\in\Sym(N)^H
\]
such that for each list and each $1\le a\le s$,
\[
                      \big(\sigma_h(i)_a\big)_{h,i}\in\mathcal D .
\]
Here $\sigma_h(i)_a$ is the $a$-th bit of the output of the permutation.
\end{lem}
\begin{proof}
Put $M=HN$. Take the kernel of a random $(M/2)\times M$ binary matrix with independent uniform entries. For any fixed list its $s$ bit columns span a subspace $W$ of dimension $s$ in which every nonzero word has weight exactly $M/2$. Indeed a nonzero binary linear functional takes the value one on exactly half the outputs in each permutation.

The chance that $W$ lies in the kernel is $2^{-Ms/2}$. Conditional on this event every row of the matrix is independently uniform in $W^\perp$. A given vector outside $W$ therefore remains in the kernel with probability $2^{-M/2}$. The chance, under the conditioning, of any nonzero kernel vector of weight less than $M/16$ is at most
\[
      2^{-M/2}\sum_{j\le M/16}\binom Mj
          \le 2^{-M/2}(16e)^{M/16}\le2^{-M/8}.
\]
Thus the expected number of admissible lists, counted as zero whenever the distance fails, is at least $\frac12(N!)^H2^{-Ms/2}$. This is at least $2^{Ms/4}$ since $N!\ge(N/e)^N$ and $s\ge8$.
\end{proof}

\pp{What the code controls}
Every binary linear combination of a fixed bit column from different lists is either identically zero or nonzero on at least $1/16$ of the pairs $(h,i)$. Linear combinations may depend on the character under test. No union bound over those characters is needed.

\section{The action on blocks}\label{blocks}
Take $t=128$ and $n\ge4t\,2^8$. Choose $N=2^s$ maximal with $4tN\le n$ and put $R=tN$. Use $R$ disjoint blocks of four points, each identified with $E=\FF_2^2$, and fix the unused points in the block operations. We have $4R>n/2$. Write
\[
        H=\max\left(1,\left\lceil\frac{4\log_2 m}{Ns}\right\rceil\right).
\]
As $N> n/(8t)$ and $s=\log_2 N$, we have $H=O(1+\log_{|A_n|}m)$. Apply Lemma~\ref{packing} and assign to each factor $z\in[m]$ a different list $(\sigma_{1,z},\ldots,\sigma_{H,z})$.

\pp{Groups and generators}
Translations by $E$ on one block are even permutations. The group of translations on all blocks in all factors is
\[
                    V=(E^R)^m\ \le\ G=A_n^m.
\]
Let $\Delta$ be the diagonal copy of $A_n$ in $G$. It contains the diagonal translations and all simultaneous permutations of the $R$ blocks, since a block transposition is a product of four transpositions. It also allows, separately at each block but simultaneously in all factors, the cyclic group of order three acting transitively on $E\setminus\{0\}$. This acts transitively on the three nonzero elements of $E^*$ as well.

Let $I=[N]$ be the initial set of blocks. For each $h\in[H]$ define $g_h$ by permuting these blocks by $\sigma_{h,z}$ in factor $z$, preserving the internal labels from $E$, and fixing the other points. Each $g_h$ is in $G$ and normalizes $V$.

Use a symmetric expanding multiset of size $b=O(1)$ and gap $\eta_0>0$ on $\Delta$ by Kassabov [K2], reducing $\eta_0$ to at most one. Combine $H$ copies of this list and $b$ copies of $(g_1,\ldots,g_H)$, and append inverse copies, obtaining a symmetric multiset $S$ of size $4bH$. For a vector $v$ put $D=8\en_S(v)/\eta_0$. Then
\begin{equation}\label{movement}
 \sup_{a\in\Delta}\|\pi(a)v-v\|^2\le4\|v-P_\Delta v\|^2\le D,\qquad
 \E_h\|\pi(g_h)v-v\|^2\le D.
\end{equation}

\section{The first degree detected by a row}\label{rows}

Index characters of $V$ by arrays $\lambda=(\lambda_{r,z})\in (E^*)^{R\times m}$ using the sign
\[
                    (-1)^{\sum_{r,z}\lambda_{r,z}(u_{r,z})}
                    \quad(u\in V).
\]
Let $\mu(\lambda)$ be the squared norm of the component of $v$ in that character space. Put
\[
                    x=\mu(\lambda\ne0)=\|v-P_Vv\|^2 .
\]
The action of a normalizing element on characters is by precomposing with inverse conjugation. A block permutation therefore moves each row entry to its image row. A block rotation acts by the dual rotation. If the normalizing element is $g$, the measure for $\pi(g)v$ is $g_*\mu$.

For each triple $(h,i,a)\in[H]\times[N]\times[s]$ define the binary function on $[m]$
\[
                    f_{h,i,a}(z)=\sigma_{h,z}(i)_a.
\]
Given a binary function $w$ on $[m]$, write $\lambda_r[w]=\sum_z w(z)\lambda_{r,z}\in E^*$. Define the level $\ell_r$ of row $r$ as the smallest number of factors in a product $w$ of the $f_{h,i,a}$ for which $\lambda_r[w]\ne0$, allowing the empty product $1$.

The level is infinite exactly for a zero row. Indeed the functions distinguish the $m$ factors. To obtain the indicator of one factor, take for each other factor a function distinguishing the pair, replace it by its complement if needed, and multiply. Expanding this product over $\FF_2$ expresses the indicator as a sum of products of the $f_{h,i,a}$. Thus the tests span all functions on $[m]$.

Write $\ell=\min_r\ell_r$. Its value is unchanged by simultaneous block permutations and by independent rotations on the blocks applied diagonally. A finite level zero means exactly that the character is nontrivial on the diagonal translations, a subgroup of $\Delta$. Hence
\begin{equation}\label{zerorow}
                   \mu(\ell=0)\le\|v-P_\Delta v\|^2\le D.
\end{equation}
All rotations used below are the same for every column of a given row. This ensures they preserve its level.

\section{A test with two minimizing rows}

Let $\mathcal A$ be the event that the minimum level is finite, at least two rows attain it, and \emph{all} rows attaining it belong to $I$. For a uniform simultaneous block permutation $\tau$ and any fixed nonzero array,
\begin{equation}\label{upper}
                   \Pr_\tau[\tau\lambda\in\mathcal A]
                      \le\frac{N(N-1)}{R(R-1)}\le t^{-2}.
\end{equation}
If there is a unique minimum the chance is zero. Otherwise any fixed two minimizing rows must both enter $I$.

\begin{lem}\label{two}
Take $\tau$ as above, rotate each block independently by a uniform member of its order-three group, writing $\rho$ for the combined diagonal rotation, and then apply $g_h$ for $h$ uniform in $[H]$. All choices are independent. For every array with $0<\ell<\infty$,
\[
             \Pr_{h,\rho,\tau}[g_h\rho\tau\lambda\in\mathcal A]
                              \ge p,\qquad p=1/(48t).
\]
\end{lem}
\begin{proof}
Fix a minimizing row $r$ and a witnessing word $f_{h_0,i_0,a}w$ of length $\ell$, so $w$ has length $\ell-1$. Consider the $E^*$-valued array
\[
           Z_{h,i}=\lambda_r[f_{h,i,a}w]
              =\sum_{z=1}^m w(z)\,\sigma_{h,z}(i)_a\,\lambda_{r,z}.
\]
One of its two binary components is nonzero at $(h_0,i_0)$. This component belongs to $\mathcal D$ by linearity. Thus $Z_{h,i}\ne0$ on at least $HN/16$ pairs.

With probability $1/t$ the row $r$ lands in $I$, and then its location $i$ is uniform on $I$. Independently choosing $h$, the chance of landing in $I$ \emph{and} having $Z_{h,i}\ne0$ is at least $1/(16t)$.

Fix a favorable $\tau,h$. Write $\lambda'=g_h\rho\tau\lambda$. The output statistic
\[
                    \sum_{j\in I} j_a\,\lambda'_j[w]\ \in E^*
\]
uses the bit $j_a$ of the label of output row $j$. The contribution of the designated input row is precisely its dual rotation applied to $Z_{h,i}$, because in column $z$ the entry moves to row $\sigma_{h,z}(i)$. Conditional on every other rotation, this contribution is uniform on the three nonzero elements of $E^*$. Therefore the statistic is nonzero with probability at least $2/3$, and in particular at least $1/3$.

Some row in $I$ then has level at most $\ell-1$. The rows outside $I$ still have levels at least $\ell$. To check that two rows minimize, take \emph{any} product $w'$ witnessing the new minimum, of length strictly less than $\ell$. In each column, $g_h$ only permutes entries in $I$. Hence
\[
                \sum_{j\in I}\lambda'_j[w']
                 =\sum_{j\in I}(\rho\tau\lambda)_j[w']=0 .
\]
Each term on the right is zero by the old minimum. At least one term on the left is nonzero, so at least two terms on the left are nonzero. Both rows minimize. This proves the claimed probability.
\end{proof}

\pp{Why use a witness for the new minimum}
The random permutation could lower the minimum by more than one. The weighted statistic with $w$ guarantees a decrease. The unweighted sum with $w'$ forces a tie even when the decrease is larger.

\pp{What is independent}
The row $r$, the word and its bit position may depend on the initial character. The three random operations have a single distribution independent of that character. Once the initial array has been fixed, the random input location is uniform and the chosen permutation index is independent of it. No independence among the $m$ permutations in a fixed generator is assumed.

\section{From the test to a spectral gap}\label{fullalt}

For any $g$ normalizing $V$, projection onto the character spaces in $\mathcal A$ gives
\[
              |(g_*\mu)(\mathcal A)-\mu(\mathcal A)|
                \le2\sqrt x\,\|\pi(g)v-v\|.
\]
Indeed each of the two projected norms is at most $\sqrt x$ since the zero character is excluded and $g$ preserves the total nonzero mass. By \eqref{movement}, the expected displacement for $\tau$ is at most $\sqrt D$, and for $g_h\rho\tau$ it is at most $2\sqrt D$, by the triangle inequality and Cauchy--Schwarz. Integrating \eqref{upper} and Lemma~\ref{two} against $\mu$ and using \eqref{zerorow} yields
\[
             p(x-D)-4\sqrt{xD}\le\mu(\mathcal A)
                                  \le t^{-2}x+2\sqrt{xD}.
\]
Since $p>t^{-2}$, we obtain $x\le C_1D$ for an absolute constant. For example take $C_1=(7/(p-t^{-2}))^2$ by considering $x\le D$ and $x>D$ separately. Thus every element of $V$ moves $v$ by at most $2\sqrt{C_1D}$.

\pp{One factor suffices}
In a nontrivial irreducible representation of $G$ choose a factor acting nontrivially. Its fixed space is zero by normality and irreducibility. In that factor alone take $u\in V$ translating every one of the $R$ blocks by a fixed nonzero vector. This is a product of $2R$ disjoint transpositions. Every conjugate in this factor is obtained by conjugating $u$ by an element of $\Delta$. By \eqref{movement} it moves $v$ by at most $2\sqrt D+2\sqrt{C_1D}$. Lemma~\ref{match} below and telescoping thus bound displacement over the whole factor by an absolute multiple of $\sqrt D$. The mean squared displacement over the factor is $2\|v\|^2$. This proves the required gap in large degrees.

\begin{lem}\label{match}
If $4R\le n<8R$ and $n\ge6$, every element of $A_n$ is a product of at most twelve conjugates in $A_n$ of a fixed matching $u$ of $2R$ transpositions. Here a matching denotes a product of disjoint transpositions.
\end{lem}
\begin{proof}
On the points of a cycle indexed cyclically by $i$, the maps $i\mapsto 1-i$ and $i\mapsto -i$ are involutions or identities whose product gives the cycle. Combining over disjoint cycles, write the given element as $pq$ with $p,q$ matchings of the same parity.

If both are odd, take one transposition $x$ from the end of $p$ and $y$ from the start of $q$. Choose a transposition $z$ disjoint from both. The middle product $xy=(xz)(zy)$ is now a product of two even matchings of two transpositions each. Thus there are at most two remaining even matchings of general size and at most two of size two.

Every even matching splits into at most two even parts of at most $2R$ transpositions, since $n/2<4R$. For the two general matchings and the two small ones we therefore need at most six parts. Pair off the transpositions in a part of size $k$. The identity
\[
            (ab)(cd)=\big((ac)(bd)\big)\big((ad)(bc)\big)
\]
expresses the part as two matchings of size $k$ on the same points. Pad each with the same matching of $2R-k$ transpositions on the unused points. This is possible since $4R\le n$ and leaves the product unchanged. Both padded matchings are conjugate to $u$ under $A_n$, since a transposition in $u$ centralizes it and can correct the parity of a conjugator.
\end{proof}

\pp{A second use of the decomposition}
For $n\ge6$ the first two paragraphs express every element of $A_n$ as at most four even matchings. Every even matching is a commutator in $A_n$. Pair its transpositions and use $[(abc),(abd)]=(ab)(cd)$, with $[x,y]=xyx^{-1}y^{-1}$, multiplying the first entries and second entries over disjoint pairs. Thus four commutators suffice also in any power, by padding shorter products with identities.

\section{The finitely many small degrees}\label{small}
Here is a separate proof for $5\le n<4t\,2^8$. It suffices to use constants depending on the individual $A_n$. Take $u=(123)$ and $h=(12)(45)$. Write $V_0=\langle u\rangle^m\simeq\FF_3^m$. For $l=\max(1,\lceil\log_2 m\rceil)$ assign distinct labels $e_z\in\FF_2^l$ to the $m$ factors. The group $T=\FF_2^l$ acts through $(h^{e_z\cdot a})_z$, $a\in T$, by the signs $\chi_z(a)=(-1)^{e_z\cdot a}$ on $V_0$.

Choose $J=128l$ elements of $T$ such that each nontrivial character is nontrivial on at least $J/16$ of them. For independent uniform choices a fixed character fails with probability at most $\binom J{J/16}2^{-15J/16}\le 2^{-J/2}$, and there are fewer than $2^l$ characters.

Choose also $J$ vectors $c_j\in\FF_3^m$ such that for every nonzero $\lambda\in\FF_3^m$,
\[
                 \Pr_{j,a}\left[\sum_z\lambda_z\chi_z(a)c_{j,z}\ne0\right]\ge1/32
\]
for uniform $j,a$. To see existence, take independent uniform vectors. If $\lambda$ has support size $b$, the corresponding $b$ sign characters are linearly independent over $\FF_3$ by their orthogonality and $3\nmid|T|$. Choose $b$ evaluation points giving an invertible matrix. Translating them all by the same $a$ preserves invertibility by column scaling.

At any fixed translate, the $bJ$ evaluations against the random vectors are independent uniform ternary scalars. If the asserted test fails, then on at least half the translates the fraction of nonzero evaluations is at most $1/16$, by Markov's inequality. Thus the probability of failure for any $\lambda$ is at most
\[
       2\sum_{b=1}^m\binom mb 2^b\binom{bJ}{bJ/16}3^{-15bJ/16}
                \le 2\sum_{b\ge1}(2m\,3^{-J/2})^b<1 .
\]
Use as generators the entire cyclic subgroups for each selected element of $T$ and each selected vector of $V_0$, with multiplicities to equalize their weights. Include the whole diagonal group with equal total weight to each of the two lists, repeating all three lists as necessary. This costs $O_n(l)$.

If the resulting energy is $e$, the distance squared to the simultaneous $T$-fixed space is at most $48e$ by character decomposition. Every $T$ element therefore moves $v$ by at most $2\sqrt{48e}$. For the cyclic subgroups $L_j$ of the vectors $c_j$ we have $\E_j\|v-P_{L_j}v\|^2\le3e$. Applying
\[
             \|v-P_{aL_ja^{-1}}v\|\le
                   \|v-P_{L_j}v\|+\|\pi(a)v-v\|
\]
shows that the mean squared distance for $aL_ja^{-1}$ is at most $390e$. The ternary test, applied on each $V_0$-character, gives $\|v-P_{V_0}v\|^2\le12480e$. The diagonal subgroup moves $v$ by at most $2\sqrt{3e}$. In any nontrivial irreducible representation choose a nontrivial factor as before. Its 3-cycles are diagonal conjugates of the copy of $u$ in this factor and generate $A_n$, so a product of bounded length depending on $n$ suffices. This proves a positive gap depending only on $n$.

Taking the worst constants over these finitely many $n$ finishes Theorem~\ref{alt}, since $l=O_n(1+\log_{|A_n|}m)$.

\section{Approaching the generation threshold}\label{pack}

We prove Theorem~\ref{fixed}. For a fixed $d$, Hall's count has exponent $d-1+o(1)$ on the base $|A_n|$ scale [J, pp.~6--7]. For a direct upper bound, each generating column has a free orbit under conjugation because $A_n$ is centerless. Two conjugate columns would force a diagonal constraint on the power. Thus $m\le |A_n|^{d-1}$. Our construction loses an arbitrarily small fraction of this exponent at a cost polynomial in the inverse loss for the gap. This includes $d=2$.

\pp{Parameters}
Fix $0<\delta<1$, and put
\[
 \theta=\delta/64,\qquad \beta=\theta/2,\qquad
 t=\lceil 6/\beta\rceil .
\]
Throughout this proof implied constants are absolute. Thresholds for $n$ or $N$ may depend on $\delta$, independently of $d,m$. We write $P$ for the smallest power of five at least $1/\theta$. In particular $P<5/\theta$ is odd and coprime to three.

\begin{lem}\label{rate}
For $N=2^s$ sufficiently large and any $H\ge1$ there is a binary linear subspace $\mathcal D$ of $(\FF_2^s)^M$, $M=HN$, whose nonzero words are supported on at least $\beta M$ symbols. A single coset of $\mathcal D$ contains the output lists of at least
\[
                              2^{(1-4\theta)Ms}
\]
different $H$-tuples of permutations of $[N]$. Each permutation has order dividing $P$ and is even. Each symbol is the full $s$-bit output on one input.
\end{lem}
\begin{proof}
Use permutations consisting of $a=\lfloor N/P\rfloor$ disjoint $P$-cycles and $r=N-Pa$ fixed points. Their number is
\[
                  \frac{N!}{P^a a!\, r!}
                         \ge 2^{(1-2\theta)Ns}.
\]
Indeed $P^aa!\le N^a$, $r!$ is bounded in terms of $\delta$, $N!\ge(N/e)^N$ and $a\le\theta N$. Every cycle is even.

Take the kernel of $u=\lceil\theta Ms\rceil$ independent uniform binary parity checks on all $Ms$ bits. The number of vectors with fewer than $\beta M$ nonzero symbols is at most $2^M2^{\beta Ms}$, by first choosing the support. The chance of a nonzero such vector in the kernel is at most
\[
             2^{M+\beta Ms-u}<1
\]
for $s>2/\theta$. Fix a kernel passing this test. There are at most $2^u$ cosets. One coset contains at least
\[
                    2^{(1-2\theta)Ms-u}\ge 2^{(1-4\theta)Ms}
\]
lists, with no conditions on particular bits. The coset is sufficient because the combinations used below have coefficients summing to zero.
\end{proof}

\pp{Where the permutations will go}
Take an absolute integer $b_0$ bounding the length of Kassabov's expanding lists on alternating groups on at least six letters. Put
\[
          B=4b_0,\quad K=100\cdot 2^{2B},\quad
          T=\left\lceil 100(K+1)/\theta\right\rceil .
\]
Choose $N=2^s$ maximal with $TN\le n$. In particular $n<2TN$. Label the letters by $\ZZ/n\ZZ$ and use $J=\lfloor n/N\rfloor-K$ disjoint intervals of length $N$ starting at $KN,(K+1)N,\ldots,(K+J-1)N$. Reserve $Y=[(K-1)N,KN)$ as an extra interval of length $N$. All intervals use integer points.

Take
\[
     a_0=1+\lfloor\theta(d-1)\rfloor,\quad b=d-a_0,\quad H=bJ.
\]
There will be $a_0$ copies of a common shift and $b$ further generators, each having $J$ permutations. Here $a_0\ge\theta(d-1)\ge\theta d/2$ and $b\ge(1-\theta)(d-1)\ge d/3$.

Since $JN\ge n-(K+1)N\ge(1-\theta)n$ and $s\ge(1-\theta)\log_2 n$ for large $n$, the number of bits in Lemma~\ref{rate} satisfies
\[
 (1-4\theta)HNs\ge(1-4\theta)(1-\theta)^3(d-1)n\log_2 n
                       \ge(1-\delta)(d-1)\log_2 |A_n|.
\]
Assign one distinct list to each of the $m$ factors. Write its permutations as $\sigma_{a,j,z}$ with $1\le a\le b$, $1\le j\le J$, $1\le z\le m$. The index $h$ of Sections~\ref{blocks}--\ref{fullalt} will be $(a,j)$.

\pp{Packing local permutations}
We use the commutator construction of P.~Hall [H]. Reiner [R, Section~3] uses the same spacing by powers of two to obtain cubic expanders for a single alternating group. Here we must also retain the independent coded permutations on the other intervals. We separate the two actions by their coprime orders.

\pp{A diagonal permutation of order dividing three}
Let $r$ be the simultaneous shift by $N$ on every factor. It is even since $N$ is even. On $X=[0,3N)$, take an expanding list for $\Alt(X)$ as above and write each entry as at most four commutators as after Lemma~\ref{match}. Each commutator has entries that are products of disjoint 3-cycles. Pad with identity commutators to obtain a list $[u_i,v_i]$, $1\le i\le B$, preserving the grouping into products for the original entries. Regard permutations of $X$ as diagonal permutations.

Put $p_j=3\cdot2^j$ for $1\le j\le2B$. Form $w$ by placing $u_i$ on $r^{p_{2i-1}}X$ and $v_i$ on $r^{p_{2i}}X$ by the indicated shifts. These intervals are disjoint and lie in $[0,(K-1)N)$. Then $w^3=1$ and
\[
        [u_i,v_i]=
        [r^{-p_{2i-1}}w r^{p_{2i-1}},\,r^{-p_{2i}}w r^{p_{2i}}].
\]
Indeed after shifting, two intervals intersect only for equal starts. All starts are multiples of $3N$ before reduction modulo $n$, and their full spread plus $3N$ is less than $n$. Equality corresponds to a prescribed nonzero ordered difference of powers of two. The sign and the power of two dividing the difference determine the ordered pair. Hence the only intersection is the common $X$.

\pp{The tuple}
For each $a\le b$, form $w_a$ by multiplying $w$ by the assigned permutations $\sigma_{a,j,z}$ on the $J$ intervals in factor $z$, for every $z$. Each $w_a$ is even in every factor. Take the $d$-tuple consisting of $a_0$ copies of $r$ and $w_1,\ldots,w_b$. If $P'$ is either $P$ or $2P$, chosen congruent to one modulo three, then
\[
                                 w_a^{P'}=w \qquad(a\le b).
\]
The common power removes all the $P$-cycles while keeping the diagonal permutation.

Fix a representation and a vector $v$. Write $e$ for the energy of this tuple and $L(g)=\|\pi(g)v-v\|$. We have $L(g^{-1})=L(g)$ and $L(gh)\le L(g)+L(h)$. Thus
\[
     L(r)^2\le 4e/\theta,\qquad
     \E_a L(w_a)^2\le6e,\qquad
     L(w)^2\le 6(P')^2 e=O(\theta^{-2}e).
\]
Since $B$ and all $p_j$ are absolute, the commutator expressions bound $L$ on the expanding list on $X$ by $O(\theta^{-1}\sqrt e)$. Its gap gives this same bound, up to an absolute constant, on all of diagonal $\Alt(X)$.

\pp{From one interval to every diagonal permutation}
We use $O(T)$ local factors per small matching and exploit their order to control displacement. To see this, write the permutation as at most four even matchings and split each matching into $O(T)$ even matchings of size at most $N/2$. This is possible because $4\mid N$. Each smaller matching moves at most $N$ letters.

Partition the letters from $0$ into intervals of length $N$, with one shorter interval at the end if necessary. Mark the letters of a small matching. Starting at the last interval, move all marked letters in the last two intervals into the penultimate one, then work backwards to the first. At each step there are at most $N$ marked letters, and two successive intervals lie in a translate $r^iX$. Use an even permutation, correcting parity by swapping two target letters inside the full interval.

The transport uses $O(T)$ factors $r^i h_i r^{-i}$ with $h_i\in\Alt(X)$ and consecutive indices. Adjacent powers of $r$ cancel to a single shift or inverse. Including the ends leaves $O(T)$ shifts in all. Perform the transported matching in $X$ and undo the transport. It follows that $L$ on every small matching is $O(T\theta^{-1}\sqrt e)$.

The pieces of each original matching are commuting involutions $m_j$. Thus $L(\prod m_j)^2\le\sum L(m_j)^2$ by simultaneous diagonalization, since a negative product requires a negative sign. Only the four original matchings need ordinary telescoping. Consequently
\begin{equation}\label{deltamove}
             \sup_{g\in\Delta} L(g)^2\ll T^3\theta^{-2}e
                                      \ll\theta^{-5} e .
\end{equation}

\pp{Reading one of the permutations}
Use $R=tN$ disjoint blocks of four points as in Section~\ref{blocks}, with the indicated new $t$. We have $4R+N\le n$ and $n/R<2T/t=O(1)$. Choose a set $Y_0$ of $N$ letters disjoint from all blocks. The points of the first $N$ blocks form four sets of $N$ letters according to their internal label in $E$. Each set is indexed by block number.

Let $s_j\in\Delta$ exchange the $j$-th assigned interval and $Y$ in order. This is even since $N$ is even. The commutator
\[
                              [w_a,s_j]
\]
acts by $\sigma_{a,j,z}$ on the assigned interval and its inverse on $Y$ in each factor $z$, fixing all other letters. For each of the four labels choose a diagonal conjugator taking the assigned interval in order to the set of that label, and $Y$ to $Y_0$ by a fixed bijection. The conjugator can be even since there are at least two remaining letters. Multiply the four conjugates of the commutator. The resulting $g_{a,j}$ acts by the desired permutation of the $N$ blocks with labels preserved, fixes the other blocks, and has an extra action entirely within $Y_0$.

This extra action centralizes $V$ and hence has no effect on the character calculation. In particular every $g_{a,j}$ normalizes $V$. Since its construction uses a bounded number of diagonal elements and occurrences of $w_a^{\pm1}$,
\[
             \E_{a,j} L(g_{a,j})^2\ll\theta^{-5}e.
\]

\pp{Applying the test with the new code}
Both inequalities in \eqref{movement} hold with $D=C_2\theta^{-5}e$ for an absolute $C_2$, using $\E_{a,j}$ in place of $\E_h$. Averaging over $\Delta$ gives $\|v-P_\Delta v\|^2\le D/2$. Keep the binary bit tests of Section~\ref{rows}. If row $r_0$ has finite minimum $\ell>0$ and witnessing word $f_{h_0,i_0,a'}w'$ of length $\ell$, then $\lambda_{r_0}[w']=0$. The vector with symbols
\[
                  \sum_z w'(z)\,\lambda_{r_0,z}\otimes \sigma_{h,z}(i)
                             \in E^*\otimes_{\FF_2}\FF_2^s
\]
has a nonzero entry, by the witness. Some binary component in the $E^*$ direction gives a nonzero word of $\mathcal D$. Indeed the coefficients on the output lists sum to zero, so their common coset representative cancels.

Thus at least $\beta HN$ pairs work. At each such pair choose a bit giving nonzero $Z_{h,i}$ as in Lemma~\ref{two}, before exposing the rotations. Its index can depend on that pair. The statistic and the tie argument there show that the probability of $\mathcal A$ after the three operations is at least
\[
                   p_*=\beta/(3t)\ge 2t^{-2}
\]
whenever the old minimum is finite and positive.

\pp{Comparing the projected norms}
For any distribution of $g$ normalizing $V$, the triangle inequality in the space of square-integrable vectors gives
\[
      \left|\sqrt{\E_g(g_*\mu)(\mathcal A)}-\sqrt{\mu(\mathcal A)}\right|
                  \le \left(\E_g L(g)^2\right)^{1/2}.
\]
Indeed project $\pi(g)v$ and $v$ onto the character spaces in $\mathcal A$. Apply this first to $g_h\rho\tau$ and then to $\tau$ alone. Since $\rho\tau\in\Delta$, the two error terms are at most $2\sqrt D$ and $\sqrt D$. Thus for $x\ge D$,
\[
 \sqrt{p_*(x-D)}
       \le\sqrt{\mu(\mathcal A)}+2\sqrt D
       \le t^{-1}\sqrt x+3\sqrt D .
\]
Since $\sqrt{p_*}-1/t\ge(\sqrt2-1)/t$, it follows in all cases that
\[
                 x=\|v-P_Vv\|^2\ll t^2 D\ll\theta^{-7} e .
\]

To finish, use the single-factor argument of Section~\ref{fullalt}. Here $n/R$ is bounded by a possibly larger absolute constant. The proof of Lemma~\ref{match} works with $4\lceil n/(4R)\rceil+4$ conjugates. Indeed each general even matching splits into at most $\lceil n/(4R)\rceil$ even parts of size at most $2R$ and each part costs two conjugates. Consequently in every nontrivial irreducible representation,
\[
                            \|v\|^2\ll\theta^{-7} e.
\]
As $\theta=\delta/64$, this proves Theorem~\ref{fixed}, with all implied constants independent of $d$.
\hfill$\square$

\section{Representation growth}\label{growth}

Write $\cls_{d,\eps}$ for the finite groups admitting a generating $d$-tuple of normalized gap at least $\eps$. Let $\rep_k(G)$ count inequivalent irreducible complex representations of dimension at most $k$. Wigderson's question, as stated in [J, Question 1.2], asks how rapidly the supremum of $\log\rep_k(G)$ over this class can grow.

\begin{thm}\label{wig}
There are absolute $\gamma>0$, $a>0$ and $k_0$ such that for every $d\ge2$, $0<\eps\le\gamma$ and $k\ge k_0$,
\[
       a d k\log k\le \sup_{G\in\cls_{d,\eps}}\log\rep_k(G)
                      \le (d-1)k\log k+O_\eps(dk).
\]
For every fixed $0<\eps<1$, the same bounds hold with $a=a(\eps)>0$ for all $d\ge d_0(\eps)$ and $k\ge k_0$.
\end{thm}

\pp{Leading coefficient as the required gap decreases}
In fact for every $0<\delta<1$, all $d\ge2$ and $0<\eps\le c\delta^7$ with $c$ from Theorem~\ref{fixed}, we have
\[
    \sup_{G\in\cls_{d,\eps}}\log\rep_k(G)
        \ \ge\ (1-\delta)(d-1)k\log k-O(dk)
\]
once $k\ge k_0(\delta)$. Thus for fixed $d$ the liminf and limsup as $k\to\infty$ of this supremum divided by $(d-1)k\log k$ both tend to one as $\eps\downarrow0$.

An analogous statement holds for powers alone. Let $m_d(n,\eps)$ be the largest $m$ at gap at least $\eps$ and tuple length $d$ for $A_n^m$, with value zero for an empty range. For fixed $d\ge2$ and sufficiently small fixed $\eps>0$, we have
\begin{align*}
 (d-1)(1-(\eps/c)^{1/7})
   &\le \liminf_{n\to\infty}\frac{\log m_d(n,\eps)}{\log |A_n|}\\
   &\le \limsup_{n\to\infty}\frac{\log m_d(n,\eps)}{\log |A_n|}
    \le d-1-d\eps.
\end{align*}
The upper bound follows from the counting argument below. The lower bound follows from Theorem~\ref{fixed} by taking $\delta=(\eps/c)^{1/7}$ and rounding down the allowed number of factors.

\begin{proof}
The upper bound is [J, Theorem 1.3]. For the stronger lower estimate put $n=k+1$ and
\[
                     m=\lfloor |A_n|^{(1-\delta)(d-1)}\rfloor .
\]
By Theorem~\ref{fixed} the power is in $\cls_{d,\eps}$. The deleted permutation representation of $A_n$ is irreducible of degree $n-1$ by double transitivity. Pulling back under the $m$ coordinate projections gives $m$ inequivalent irreducibles, with distinct kernels. Hence
\[
               \log\rep_k(A_n^m)\ge \log m
                          \ge (1-\delta)(d-1)k\log k-O(dk),
\]
by Stirling's estimate. Taking $\delta=1/2$ and $\gamma=c/2^7$ proves the first lower bound of the theorem for large $k$, uniformly in $d\ge2$.

\pp{Raising the gap at linear cost}
For completeness we give the amplification argument. Fix $\eps<1$ and put $q=1-\eps$. Start from a $d'$-tuple of gap at least $\gamma$ and append its inverses and $2d'$ identities. On any nontrivial irreducible representation the mean $M$ of the resulting $4d'$ unitaries has spectrum in $[0,1-\gamma/2]$. Reduce $\gamma$ to at most one if necessary.

For any $\delta>0$ and every list size $l$ we have a symmetric stochastic matrix $P$ with entries multiples of $1/b_0$, for one fixed integer $b_0=b_0(\delta)$, with $\|P-J_l\|\le\delta$ where $J_l$ averages the $l$ positions. Indeed use [K2] in the action on $l$ points, add equal laziness and take a fixed power. The action is transitive for $l\ge5$ so there are no other invariant vectors. For $l<5$ use $J_l$. A common multiple of the finitely many possible denominators suffices.

For a list of $l$ group elements with representation matrices $U_i$ and mean $M$, take the products with matrices $U_iU_j$, with multiplicity $b_0P_{ij}$. The new length is $b_0l$. Its mean $M'$ satisfies
\[
        \|M'-M^2\|\le\delta .
\]
Indeed the difference is the compression of $(P-J_l)\otimes I$ between the two isometries $v\mapsto l^{-1/2}(U_i^*v)_i$ on the left and $v\mapsto l^{-1/2}(U_jv)_j$ on the right.

After $h$ steps the norm is at most
\[
                   (1-\gamma/2)^{2^h}+(2^h-1)\delta.
\]
This follows by comparing with repeated squaring and using that all means are contractions. Choose $h$ and then $\delta$ so this is at most $q/2$. The length is $M_0d'$ with $M_0=4b_0^h$. For all sufficiently large $d$ take $d'=\lfloor d/M_0\rfloor\ge2$ and append identities to reach $d$. The norm is now at most $q/2+M_0/d\le q$. Symmetrizing in the adjacency operator preserves this upper bound on nontrivial irreducibles. Use the first construction with $d'$ instead of $d$ and $d'\ge d/(2M_0)$. This proves the second assertion.
\end{proof}

\pp{Counting columns at a prescribed gap}

We prove a bound on each finite power, using the almost-intertwiner idea from [J, Theorem~1.13]. If a generating $d$-tuple on $A_n^{m_n}$ has normalized gap at least $\eps>0$, then
\[
         m_n\le 2^n\left(\frac{n!}{k!}\right)^{d-1}
         \qquad(0\le k\le n,\ (d-1)k<d\eps(n-1)).
\]
Conjugate each column independently by an element of $\Sym(n)$ to put its first permutation in a fixed form for its cycle type. This is an automorphism of the product. There are at most $2^n$ such types, by counting ordered compositions.

Take two different column positions with resulting tuples $x,y$. The product acts transitively on $\{1,\ldots,n\}^2$ through those two positions. The vector $u=\one_{\rm diag}-1/n$ is orthogonal to the constants and has squared norm $n-1$ in counting measure. The squared displacement of $u$ under $(x_i,y_i)$ is twice the number $d_H(x_i,y_i)$ of inputs on which the permutations differ. Indeed the image of the diagonal meets it at exactly the common values from agreeing inputs. Thus
\[
              \sum_{i=1}^d d_H(x_i,y_i)\ge d\eps(n-1).
\]
When the first entries agree, some other entry must differ on the first $n-k$ inputs. The number of partial permutations on these inputs is $n!/k!$. This proves the bound, also valid trivially for $m_n\le1$.

Take $k=\lfloor an\rfloor$ for $0<a<\min(1,d\eps/(d-1))$. Stirling's formula gives an upper exponent of $(1-a)(d-1)$ on the $|A_n|$ scale. Letting $a$ tend to $d\eps/(d-1)$ gives the stated bound in the small-gap range.

\pp{Scope}
This gives an affirmative answer to [J, Question 1.12], including $f(n)=|A_n|$. For that choice, bounded list lengths can be made a single length by repeating lists to a common multiple. It also establishes the necessity of the factor $\log k$ in the order of Wigderson's bound. The proof does not determine the best leading coefficient, nor does it treat every individually prescribed pair of small $d$ and large gap. In particular it is consistent with [J, Theorem 1.13], which bounds the size of an expanding power strictly below the asymptotic generation threshold for the same $d$.

\pp{Dependence on the gap}
The exponent $7$ quantifies one construction. For fixed $\eps$ the bounds for $m_d(n,\eps)$ leave a difference between losses of order $\eps$ and $\eps^{1/7}$ as $\eps$ decreases. Improving this dependence is a separate problem.

\pp{Reproducibility}
The ancillary script \texttt{check-alternating.py} checks the row test, the conditioning count on a small code, and the support and commutator identities on examples. The script \texttt{check-rate.py} tests the power and four conjugates used in Section~\ref{pack}. It uses small parameters so all relevant choices can be enumerated. These checks illustrate the identities used in the proof. The arguments above prove the estimates for the full range of parameters.

\section*{Sources}

[J] U.~Jezernik, \href{https://arxiv.org/abs/2610.37399}{\emph{Representation and abelianization growth, particularly along expanding sequences}}. See \href{https://arxiv.org/pdf/2610.37399\#page=3}{Question 1.2 and Theorem 1.3}, \href{https://arxiv.org/pdf/2610.37399\#page=7}{Question 1.12 and Theorem 1.13}, and \href{https://arxiv.org/pdf/2610.37399\#page=42}{Section 6.1}. We use the representation growth upper estimate from this paper. The counting argument in this part sharpens the upper exponent $d-1-\eps/160$ for alternating powers in Theorem~1.13.

[LS] A.~Lubotzky and Y.~Shomroni, \href{https://arxiv.org/pdf/2611.21492\#page=3}{\emph{Expansion in powers of simple groups of Lie type}}, Conjecture 1.4.

[K2] M.~Kassabov, \href{https://arxiv.org/pdf/math/0505624\#page=2}{\emph{Symmetric groups and expander graphs}}, Theorem 2. Bounded degree and uniform edge expansion give uniform one-sided normalized spectral gap by the Cheeger inequality.

[H] P.~Hall, \emph{The Frattini subgroups of finitely generated groups}, Proc.\ London Math.\ Soc.\ (3) \textbf{11} (1961), 327--352, Section~1.5 and Theorem~7.

[R] A.~Reiner, \href{https://arxiv.org/abs/2612.47259}{\emph{Symmetric Groups as Cubic Expanders}}, arXiv:2612.47259, Theorem~1.2 and Section~3.

[W] Z.~Wang, \href{https://hexagonmath.org/pdf/2612.12230v1\#page=6}{\emph{Spectral gaps for sparse conjugate involutions on products of compact classical groups}}, Hexagon 2612.12230v1, Lemmas~3.1--3.2.

\pp{Relation to the other families}
For groups of Lie type and the finitely many sporadic groups, see Part I. The two proofs are independent. In both the first test detected by a character controls the cost of passing from a short list to an entire abelian subgroup.

\startpart{rank-one}{Random pairs in fixed characteristic}
\section{Statement}

Fix one of the following two families.
\begin{enumerate}[leftmargin=1.6em,itemsep=3pt]
\item $G(q)=\Sz(q)$, $q=2^f$ with $f\ge3$ odd.
\item $G(q)=\PSL_2(\FF_q)$, $q=p^f\ge4$ with a fixed prime $p$.
\end{enumerate}

\begin{thm}\label{szmain}
There is an absolute $\eta>0$ with the following property. For any cutoff $Q$, take a finite or countable product
\[
               \mathcal G=\prod_{q\ge Q} G(q)^{m(q)},
                    \qquad 0\le m(q)\le q^{1/100}
\]
over the allowed field sizes. Choose $a,b$ independently by product uniform measure. With probability $1-o(1)$ as $Q\to\infty$, the tuple $(a,a^{-1},b,b^{-1})$ has absolute normalized gap at least $\eta$ on \emph{every} nonempty finite coordinate projection, simultaneously. The error is uniform in $p$ and the multiplicities. In particular these elements generate topologically on this event.
\end{thm}

A single field supplies the polynomial-power input in Part I. The assertion for many fields is used for arbitrary mixed products. A separate argument is needed to put all characteristics together.

Lubotzky and Shomroni [SZ, Theorem~1.3] state a quantitative random-pair theorem for a power of a single Suzuki group. We draw on their strategy, especially the simultaneous word estimates and the entropy argument on a tree of prefixes. We supply the proof here without assuming any result of [SZ].

\section{The argument and the weights}

The estimates are on an arbitrary nonempty finite projection $K=\prod_{i\in I}G_i$, where $G_i=G(q_i)$, $M_i=|G_i|$, $s=|I|$ and $N=\prod_i M_i$. Write
\[
  \ww(J)=\sum_{i\in J}\log M_i,\qquad
  R_J=\prod_{i\in J}q_i,\qquad W=\ww(I)=\log N .
\]
All logarithms are natural unless indicated otherwise. We have $2\log q_i\le\log M_i\le5\log q_i$ for large fields. All asymptotic errors are uniform as $\min_i q_i\to\infty$. In particular $s=o(W)$.

\pp{One length for each projection}
For the walk length $l=\lceil20W\rceil$, some coordinates may be far too small to apply estimates on words of that length. Discarding them temporarily costs little. In fact
\begin{equation}\label{light}
       \ww(\{i:q_i<l^{50}\})
              \ll l^{1/2}\big(\log(l+1)\big)^2=o(W).
\end{equation}
There are $O(\log(l+1))$ powers of one prime below $l^{50}$, each appearing at most $l^{1/2}$ times. Their individual log orders are $O(\log(l+1))$. The implied constants do not depend on the prime.

\pp{Plan}
A common free word on two generators must escape cosets on sets of coordinates of large weight. We prove this at every required length. If flattening fails, a set of small power growth inherits those escape bounds up to a factor $N^{o(1)}$. A random multiplier supported in a bounded power of this set mixes the individual coordinates outside a set of weight $o(W)$. The multiplier increases entropy at intermediate branching sizes. The large branches project surjectively. Tiny branches would force dependence through homomorphisms, contrary to escape. Finally Plancherel on the support of each irreducible representation gives an absolute gap.

\section{Single-group facts and notation}

Let $G=G(q)$, $M=|G|$ and let $D$ be the minimum dimension of a nontrivial irreducible complex representation of $G$. We use for all large $q$
\begin{equation}\label{data}
                 D\ge M^{0.29},\quad
                 \min_{x\ne1}|\cl_G(x)|\ge M^{0.59}.
\end{equation}

\pp{Suzuki groups}
Here $M=q^2(q^2+1)(q-1)<q^5$. The degree bound follows from [BGT, Theorem 2.2], applied to nontrivial irreducibles, giving $D\gg q^{3/2}$. For the other facts see Downs and Jones [DJ, Sections 2.1--2.2]. We spell out the centralizer argument for the collision estimate below.

Every even-order element has order two or four, and a Sylow $2$-subgroup has order $q^2$ and class at most two. The odd part of $M$ is a product of three pairwise coprime numbers $q-1,q+\sqrt{2q}+1,q-\sqrt{2q}+1$, realized by cyclic subgroups. In particular every odd Sylow subgroup is cyclic. The maximal cyclic subgroups of odd order intersect pairwise trivially. A nontrivial even-order element cannot commute with a nontrivial odd-order element since their product would have mixed order. Thus the centralizer of a nontrivial even-order element is a $2$-group. Two commuting odd-order elements generate a cyclic group since it is abelian with cyclic Sylow subgroups. The centralizer of a nonidentity odd-order element is therefore its unique maximal cyclic subgroup of odd order. In all cases the centralizer has size at most $q^2$ and class at most two. This gives \eqref{data}.

The group $G$ is nonabelian simple, and every automorphism is inner followed by a field automorphism acting on the defining matrices [DJ]. Its effect on the characteristic polynomial is coefficientwise Frobenius.

\pp{Projective linear groups}
Here $M=q(q^2-1)/\gcd(2,q-1)$. In a nontrivial irreducible representation, the upper unipotent subgroup acts nontrivially by simplicity. A nontrivial additive character occurring there has a full orbit under the square scalars, of size at least $(q-1)/2$, by conjugation with the diagonal torus. This gives the degree bound.

A nonscalar lift $A\in\SL_2(\FF_q)$ has matrix centralizer consisting of $uI+vA$. Indeed choose a vector $z$ with $z,Az$ a basis. A commuting matrix is determined by its value at $z$. For fixed $v$ the determinant-one condition is a monic quadratic in $u$. The projective centralizer may also conjugate $A$ to $-A$, costing at most a factor of two. Thus its size is at most $4q$, giving the class bound.

\pp{Proper subgroups and invariants}
For $\PSL_2(\FF_q)$ use Dickson's classification [G, Theorems~2.1--2.2]. Each proper subgroup for large $q$ is contained in a solvable subgroup of derived length at most three, an exceptional subgroup of order at most $60$, or a subfield subgroup conjugate in $\PGL_2$ to a subgroup of $\PGL_2(\FF_{q_0})$ with $\FF_{q_0}$ a proper subfield. This covers the point stabilizers and torus normalizers in the first case. The invariant
\[
                          \chi(A)=(\tr A)^2/\det A
\]
does not depend on a choice of matrix representative. In the third case it takes values in that subfield. Indeed for semisimple elements the eigenvalue ratio $r$ has order dividing $q_0-1$ or $q_0+1$, so $\chi=2+r+r^{-1}$ is fixed by the $q_0$-power map. A unipotent has $\chi=4$. Every automorphism acts on $\chi$ by a field automorphism, since the automorphism group is $\mathrm{P}\Gamma\mathrm L_2(q)$ [G, after Theorem~2.2].

For $\Sz(q)$ use [BGT, Lemma~3.2]. The two alternatives are a solvable subgroup of derived length at most three or a conjugate of a proper subfield subgroup. Here our invariant is the entire characteristic polynomial, with coefficients in the proper subfield in the latter case.

\pp{Measures}
For a finite group we use counting measure in every norm. Write $\wt\mu(x)=\mu(x^{-1})$ for real measures and $\mu^{*l}$ for a convolution power. The uniform measure on a set $A$ is $u_A$. In a unitary representation $\pi$ let $\pi(\mu)=\sum_g\mu(g)\pi(g)$. The energy of a symmetric probability measure is
\[
       \en_\mu(v)=\langle (I-\pi(\mu))v,v\rangle
                  =\tfrac12 \E_{g\sim\mu}\|\pi(g)v-v\|^2 .
\]
An absolute gap of at least $\eta$ means $\|\pi(\mu)\|_{\mathrm{op}}\le1-\eta$ in every nontrivial irreducible representation. It implies a one-sided gap at least $\eta$.

We use the following growth fact in either family. If $A$ is a symmetric generating set containing the identity, then either $A^3=G$ or $|A^3|\gg |A|^{1+\epsilon_0}$ for an absolute $\epsilon_0>0$ [PS, Theorem~4]. For Suzuki groups the approximate-group version of [BGT, Theorem~2.1] also suffices.

\section{Two families of cosets}\label{cosets}
Set $\beta=1/4000$. For $J\subseteq I$ nonempty, consider the following subgroups $H\le K$ and their cosets.
\begin{enumerate}[leftmargin=1.6em,itemsep=6pt]
\item Impose membership in a proper subgroup of $G_i$ for each $i\in J$ independently. All other entries are unrestricted.
\item Impose $z_j=\phi_j(z_{i(j)})$ for $j\in J$, with $i(j)\in I\setminus J$, $q_{i(j)}=q_j$ and $\phi_j$ an isomorphism. Several outputs may use the same input. Again all other entries are unrestricted.
\end{enumerate}

Call a probability measure $\xi$ on $K$ dispersed here if every such coset satisfies
\begin{equation}\label{escape}
          \xi(xH)\le \exp\big(W^{3/4}-\beta\ww(J)\big).
\end{equation}
These subgroup families are closed under conjugation by $K$, so convolution on either side by an arbitrary probability measure preserves the bound. The additive allowance in the exponent absorbs \eqref{light}.

\begin{prop}\label{random}
With probability $1-o(1)$ over the choice of the pair in Theorem~\ref{szmain}, for \emph{every} nonempty finite projection indexed by $I$, the projected four-entry measure $\mu_I$ satisfies
\[
              \mu_I^{*l}\text{ is dispersed},\qquad l=\lceil20W\rceil .
\]
\end{prop}

\pp{Why these two families suffice}
A homomorphism from a product of nonabelian simple groups to a simple group either lands in a proper subgroup or is an isomorphism on a single factor and trivial on the others. In the surjective case the factor images are normal and mutually commuting. In either of our families the order is strictly increasing with the field size at fixed characteristic. Thus isomorphisms only arise at equal field sizes.

\section{Word estimates and simultaneous escape}
\pp{Suzuki groups}
Write $p_x(T)$ for the characteristic polynomial in the defining four-dimensional representation over $\FF_q$. If $w$ is a nonidentity reduced word in the free group on two generators of length $1\le L\le q^{1/10}$ and $a_0,b_0$ are independent uniform in $G$, then
\begin{equation}\label{word}
        \sup_{P}\Pr\left[p_{w(a_0,b_0)}=P\right]\ll L q^{-1/2}.
\end{equation}
Indeed all the polynomials have leading and constant coefficient one. If any specified intermediate coefficient is nonzero, use [BGT, Lemma 4.3]. If all are zero, Cayley--Hamilton in characteristic two gives $w(a_0,b_0)^4=1$. The free word $w^4$ is nontrivial and of length at most $4L$. By [BGT, Lemma 3.4] it does not vanish identically on two copies of the large Bruhat cell for large $q$. As in [BGT, Appendix B], after clearing the diagonal denominators at least one matrix entry of $w^4-I$ gives a nonzero test on the cell. Its degree in the parameters and their $2^{(f+1)/2}$ powers treated as separate variables is $O(L)$, by multiplying the entry formulas for letters and inverses. Lemma 4.2 there bounds the probability by $O(Lq^{-1/2})$ on the cell. The omitted fraction is $O(q^{-2})$. This justifies the estimate at the lengths used here.

\pp{Projective linear groups}
For independent uniform $A,B$ in $\SL_2(\FF_q)$ and a nontrivial reduced word $w$ of length $L$,
\[
                      \sup_c\Pr[\tr w(A,B)=c]\ll L/q.
\]
To see nonconstancy in every characteristic, work over the algebraic closure with an indeterminate $t$. Substitute $A=\mathrm{diag}(t,t^{-1})$ and $B=U A U^{-1}$ for a constant invertible matrix $U$ with no zero entries. Cyclically reduce $w$, which leaves the trace unchanged. The coefficient at the highest possible positive power of $t$ is the trace of the product of the leading rank-one projections for the successive letters.

Write each such projection as $v_j\lambda_j$, with $\lambda_j(v_j)=1$. The coefficient is the cyclic product of $\lambda_j(v_{j+1})$. Consecutive equal letters contribute one. A change of generator contributes an entry of $U$ or $U^{-1}$, all nonzero. Inverse neighbors, including across the ends, do not occur. This proves nonconstancy even on the chart of nonzero top left entries, since both substituted entries are nonzero Laurent polynomials.

On this chart write the lower right entry as $(1+bc)/a$ in terms of the other entries $a\ne0,b,c$ of a determinant-one matrix. Clearing the top left denominators of the two matrices yields a nonzero polynomial of degree $O(L)$ for each prescribed trace value. The elementary polynomial zero bound gives $O(L/q)$. The complement of the chart has probability $O(1/q)$. For projective inputs use independent uniform determinant-one lifts. Since a specified $\chi$ fixes at most two possible trace values, the same bound holds for $\chi$.

\pp{The free walk}
The endpoint of the simple free walk of length $l$ has all atoms at most $(\sqrt3/2)^l$. For the function $3^{-|x|/2}$ on the free group, averaging over one step gives at most $\sqrt3/2$ times the function, including at the identity. It dominates the indicator of the identity. Translation gives the atom bound.

We also use the third derived word, obtained from eight independent free endpoints of length $2l$ by pairing them into commutators, then repeating twice. The chance it is the identity is $O((l+1)^3(\sqrt3/2)^{2l})$. Indeed suppose independent $U,V$ of length at most $r$ have atoms at most $p_0$. For any prescribed value of $[U,V]$, either $U=1$ or the possible $V$ lie in a coset of a cyclic centralizer. At most $4r+1$ members of such a coset have length at most $r$, by taking quotients. Thus the maximum atom increases by a factor at most $4r+2$ per round. Here the centralizer fact follows from the free action on the tree. A commuting element acts by a translation on the axis of a nontrivial element. Translation length is at most word length, and the action on vertices is free.

\pp{Test lengths}
We test each nonempty finite set $J$ at all integer lengths $l$ such that
\begin{equation}\label{test}
                  20\log R_J\le l\le\min_{i\in J}q_i^{1/50}.
\end{equation}
This includes the length for any projection containing $J$ once the small fields of \eqref{light} have been removed from the tested indices. In this range words of length at most $128\cdot 60!\,l$ have length at most $q_i^{1/10}$ for every tested $i$, for all sufficiently large $Q$.

\begin{proof}[Proof of Proposition~\ref{random}]
Fix $J,l$ satisfying \eqref{test}. All walk samples use independent free words but the same generator pair. At each sample one word is evaluated in all coordinates. We first estimate the probabilities of three events, averaging over both the free words and the generator pair.

\pp{Solvable and exceptional subgroups}
Sample sixteen independent endpoints at length $l$ and take the left quotient of each consecutive pair. These give eight independent endpoints at length $2l$. If all sixteen original points lie in a single coset prescribing at each tested coordinate a group of derived length at most three or order at most $60$, then the third derived word of the eight quotients, raised to the power $60!$, is trivial throughout $J$.

Test this last identity. Since a free group is torsion-free, the free failure term is bounded as above. For a nontrivial free word use the single-coordinate estimates on the invariant at the identity. Conditional on the word, the pairs in $J$ are independent. Thus the mean probability is at most
\[
    O((l+1)^3(\sqrt3/2)^{2l})
        +\prod_{i\in J}(C l q_i^{-1/2})\le R_J^{-0.14}.
\]

\pp{Proper subfields}
If two endpoints are in one such coset, the invariant of their left quotient belongs to a proper subfield at every tested coordinate. In the Suzuki case this means that all intermediate coefficients lie in a proper subfield. For a given nontrivial free word the chance of the latter event is
\[
                 O\big((1+f q^{1/3})l q^{-1/2}\big).
\]
Indeed either all three intermediate coefficients vanish or some one of them has a prescribed nonzero value from one of the proper subfields. Use \eqref{word} for the first case and [BGT, Lemma~4.3] for the others. A proper divisor of an odd $f$ is at most $f/3$.

For the projective linear groups the corresponding probability is $O(f q^{1/2}l/q)$, since all proper subfields have size at most $q^{1/2}$. In either family it is at most $q^{-0.144}$ for large $Q$, by $l\le q^{1/50}$. Hence the mean probability of the simultaneous subfield test is at most
\[
                      (\sqrt3/2)^{2l}+R_J^{-0.144}\le R_J^{-0.14}.
\]

\pp{Graphs}
Specify an input of the same field size outside $J$ for each tested coordinate. If two endpoints lie in one coset of the second kind, the invariant of their left quotient at each output is a Frobenius transform of its value at the corresponding input. Test this necessary condition. Conditional on a nontrivial free word for the quotient and on all input pairs, there are at most $f_i$ possible values at each tested coordinate. Output pairs are still independent. Thus the mean probability is at most
\[
              (\sqrt3/2)^{2l}
                 +\prod_{i\in J}(C f_i l q_i^{-1/2})\le R_J^{-0.14}.
\]

\pp{A simultaneous choice}
For a fixed test, its probability over words after choosing the generators exceeds $R_J^{-0.08}$ with probability at most $R_J^{-0.06}$ by Markov. The lengths in \eqref{test} number at most $R_J^{0.02}$, and there are at most $R_J^{0.01}$ choices of graph inputs. Thus the chance that any test fails is at most
\begin{align*}
             3\sum_{\emptyset\ne J\text{ finite}}R_J^{-0.03}
       &=3\left(\prod_{q\ge Q}(1+q^{-0.03})^{m(q)}-1\right)\\
       &\le3\left(\exp\!\left(\sum_{p^f\ge Q}p^{-0.02 f}\right)-1\right)=o(1).
\end{align*}
For the Suzuki family take $p=2$. The tail of the geometric sum is bounded by $Q^{-0.02}/(1-2^{-0.02})$. There is no charge for the other coordinates in an ambient projection.

Fix a pair passing all tests and an arbitrary finite projection $I$. In a coset test on $J\subseteq I$, drop the constraints from $q_i<l^{50}$ and write $J'$ for the retained outputs. The removed weight is $O(W^{1/2}(\log(W+1))^2)$. If testing graph equations, the original inputs are still available and outside $J'$. If testing proper subgroups, retain one of the two kinds, solvable or exceptional versus subfield, of weight at least $\ww(J')/2$.

Write $J''$ for the final set. If nonempty, \eqref{test} holds. If the original coset mass is $\alpha$, the chance of satisfying the necessary test on $J''$ is at least $\alpha^{16}$, since at most sixteen independent samples are required. Hence
\[
       \alpha\le R_{J''}^{-0.08/16}
                 \le \exp(-0.001\ww(J''))
                 \le \exp(-0.0005\ww(J')).
\]
The last bound also holds when $J'$ is empty. This implies \eqref{escape} for all sufficiently large $Q$, proving the proposition.
\end{proof}

\section{An energy lemma}\label{bsg}
We give the multiplicative energy argument used below. Throughout a sequence with $\min_i q_i\to\infty$, both the number and the sizes of the factors may vary. In the next two lemmas $p$ denotes a squared norm. A factor $N^{o(1)}$ denotes a quantity whose logarithm divided by $\log N$ tends to zero. A bounded number of such factors has the same property.

\begin{lem}\label{popular}
Let $\xi$ be a symmetric probability measure on $K$ and put $p=\|\xi\|_2^2$. If $\|\xi*\xi\|_2^2\ge p N^{-o(1)}$, there are symmetric sets $P\subseteq K$ containing $1$ such that $|P|=p^{-1}N^{o(1)}$, $|P^k|\le |P|N^{o(1)}$ for each fixed $k\ge1$, and
\[
                        u_P(g)\le N^{o(1)}(\xi*\xi)(g)
\]
pointwise.
\end{lem}

\begin{proof}[Proof of Lemma~\ref{popular}]
Let $F=\xi*\wt\xi\le p$ by Cauchy--Schwarz, and choose $0<\theta\le1$ with $\theta=N^{-o(1)}$ and
\[
         \sum_{x,y}\xi(x)\xi(y) F(xy^{-1})=\|F\|_2^2\ge\theta p .
\]
Take $A=\{x:\theta p/16\le\xi(x)\le16p/\theta\}$ and $L=\{z:F(z)\ge\theta p/16\}$. The contribution from an endpoint of smaller weight is at most $\theta p/16$ for each side, by summing $F$ first. The total mass of endpoints above the upper threshold is at most $\theta/16$ on each side, by the squared norm of $\xi$. Their contribution on either side is at most $\theta p/16$. The pairs with $xy^{-1}\notin L$ contribute at most $\theta p/16$.

Make a bipartite graph between two copies of $A$ by $xy^{-1}\in L$. We retain at least $\theta p/2$ in the sum. Each summand is at most $(16p/\theta)^2p$, so the number of edges is at least $p^{-2}N^{-o(1)}$. Since $|A|,|L|\le16/(\theta p)$, we have $n=|A|=p^{-1}N^{o(1)}$ and edge density $\delta=N^{-o(1)}$.

\pp{A neighborhood}
Call an ordered pair on the left bad if it has fewer than $\delta^2 n/64$ common neighbors. For uniform right vertex $b$ let $W$ be its neighborhood. The expectation of $|W|^2$ is at least $\delta^2 n^2$ while the expected number $B(W)$ of bad pairs in $W$ is at most $\delta^2 n^2/64$. Choose $b$ with $|W|^2-16B(W)\ge 3\delta^2 n^2/4$. Remove from $W$ all vertices with more than $|W|/4$ bad partners there, leaving $A'$ of size at least $|W|/2$.

At least $|W|/2$ elements of $W$ are good partners of both members of any fixed pair in $A'$.

Let $T$ be the set of ratios $xy^{-1}$ of good left pairs. Each has at least $\delta^2 n/64$ distinct representations as $(xz^{-1})(yz^{-1})^{-1}$ using common neighbors $z$, with both parenthesized factors in $L$. Thus $|T|\le64|L|^2/(\delta^2 n)$. For any $x,y\in A'$ there are at least $|W|/2$ distinct representations of $xy^{-1}$ as $(xz^{-1})(yz^{-1})^{-1}$ with both factors in $T$. Hence
\[
          |A'A'^{-1}|\le2|T|^2/|W|\le p^{-1}N^{o(1)}.
\]

Put $d=|A'|=p^{-1}N^{o(1)}$, $Q=|A'A'^{-1}|/d=N^{o(1)}$, and let $r(g)$ count representations as $x^{-1}y$ with $x,y\in A'$. By counting quadruples, $\sum r(g)^2$ equals the corresponding sum for $xy^{-1}$. The latter is at least $d^3/Q$ by Cauchy--Schwarz. Let
\[
                       P=\{g:r(g)\ge d/(2Q)\}.
\]
The complement contributes at most $d^3/(2Q)$ since $\sum r(g)=d^2$. Thus $d/(2Q)\le |P|\le 2Qd$. This set is symmetric and contains the identity. Every $g\in P$ satisfies
\[
               (\wt\xi*\xi)(g)\ge r(g)(\theta p/16)^2
                                \ge p N^{-o(1)},
\]
giving the pointwise inequality since $\xi$ is symmetric.

For each product $g_1\cdots g_k$ with the $g_i$ in $P$, fix one such factorization and vary representations $g_i=x_i^{-1}y_i$ as above. The tuple
\[
                (x_1,\ y_1x_2^{-1},\ldots,\ y_{k-1}x_k^{-1},\ y_k)
\]
determines the product and, given its fixed factorization, all the $x_i,y_i$ in succession. Counting the tuples gives
\[
               |P^k|(d/(2Q))^k\le d^2(Qd)^{k-1}.
\]
This proves the lemma.
\end{proof}

\section{Mixing the marginal distributions}\label{marginal}

\begin{lem}\label{one}
For each fixed $\alpha>0$ there is an integer $h$ independent of $q$ with this property for all large $q$. If a symmetric probability measure $\omega$ on $G$ has mass at most $M^{-\alpha}$ on every coset of every proper subgroup, then $\omega^{*h}(x)\le 2/M$ for every $x\in G$.
\end{lem}
\begin{proof}
First there is a fixed $\delta>0$ such that if $p=\|\omega\|_2^2>M^{-0.9}$ then $\|\omega*\omega\|_2^2\le M^{-\delta}p$. Otherwise take a sequence $q\to\infty$ with ratio at least $M^{-o(1)}$. Apply Lemma~\ref{popular} with $s=1$. Its pointwise conclusion and the coset bound on $\omega*\omega$ imply that $P$ generates $G$. Also $p\le\max\omega\le M^{-\alpha}$. Thus
\[
                M^{\alpha-o(1)}\le |P|\le M^{0.9+o(1)}.
\]
But $P$ is symmetric and contains $1$. By [PS, Theorem~4] either $P^3=G$ or $|P^3|\gg|P|^{1+\epsilon_0}$, contradicting $|P^3|\le |P| M^{o(1)}$ in both cases.

The coset bound persists under convolution, so boundedly many squarings give a measure $\nu$ with squared norm at most $M^{-0.9}$. For every nontrivial irreducible representation $\pi$, Plancherel and \eqref{data} imply
\[
         \|\pi(\nu)\|_{\mathrm{op}}\le
               (M\|\nu\|_2^2/D)^{1/2}\le M^{-0.095}.
\]
On the orthogonal complement of the constants the same bound holds in the regular representation. After 20 more convolution factors the entrywise error from $1/M$ is at most $M^{-1.9}$, by the operator norm. Use a fixed number of squarings, since the squared norm never increases.
\end{proof}

\begin{lem}\label{multiplier}
Suppose $P$ as in Lemma~\ref{popular} is obtained from a dispersed measure $\xi$. There is a random $Y$ supported on $P^{h_0}$ for an absolute $h_0$ such that the marginal at $i$ is pointwise at most $2/M_i$ except on indices of total weight $o(W)$.
\end{lem}
\begin{proof}
Start with $u_P$. Whenever an unselected coordinate $i$ has marginal mass greater than $M_i^{-\beta/2}$ on a coset of a proper subgroup, condition on this event and select that coordinate. If $J$ has been selected, the combined event has initial mass at least $\exp(-\beta\ww(J)/2)$. By Lemma~\ref{popular} and \eqref{escape} it has mass at most $N^{o(1)}\exp(-\beta\ww(J))$. Hence $\ww(J)=o(W)$. In the final conditional law all unselected coordinates have the needed coset bound. Symmetrize by averaging with the inverse law, which preserves these bounds because we test cosets of all proper subgroups. Take the product of $h_0$ independent samples from this symmetric law, using Lemma~\ref{one} with $\alpha=\beta/2$ in each unselected coordinate. Since $P=P^{-1}$, this product has the asserted support.
\end{proof}

\section{Two collision bounds}

For a discrete variable $Z$ let $\ent(Z)$ denote Shannon entropy with natural logarithms. If $u$ is its probability mass function, then $\ent(Z)\ge-\log\|u\|_2^2$ by Jensen's inequality. We use the same convention for conditional entropy, averaging the individual conditional entropies.

\begin{lem}\label{collision}
Let $X,X'$ be independent and uniform on two subsets of $G$, each of size $d$. Let $y$ be drawn independently from any distribution bounded pointwise by $2/M$. For $1\le d\le M^{0.93}$ and all large $q$ we have
\[
                     \E_y\ent(X y X')\ge 1.04\log d ,
\]
where entropy is computed with $y$ held fixed. For every fixed $y$ and all $d$, the lower bound $\log d$ holds.
\end{lem}

\begin{proof}
The last bound follows by conditioning on $X'$. For the gain let $u,v$ be the two uniform mass functions. The collision probability for fixed $y$ is $\|u*\delta_y*v\|_2^2$. First use uniform $y$. Equality of two independent products $X y X'=Z y Z'$ requires $Z^{-1}X=y Z'(X')^{-1} y^{-1}$. The two sides are both the identity with probability $d^{-2}$. Otherwise for fixed endpoints the condition is impossible or costs at least the size of a nontrivial conjugacy class in reciprocal probability. For the allowed $y$ law this proves
\[
           \E_y\|u*\delta_y*v\|_2^2
                         \le d^{-2}+2M^{-0.59}.
\]

For a second estimate, write $U_\pi=\pi(u), V_\pi=\pi(v)$ for each irreducible representation of degree $d_\pi$. For uniform $y$, Schur orthogonality gives
\[
         \E_y\|U_\pi\pi(y)V_\pi\|_{\rm HS}^2
                      =\|U_\pi\|_{\rm HS}^2\|V_\pi\|_{\rm HS}^2/d_\pi .
\]
Here the Hilbert--Schmidt norm uses ordinary trace. By Plancherel, the contribution of all nontrivial representations to the mean collision probability is at most
\[
 \frac{1}{M}\sum_{\pi\ne1}\|U_\pi\|_{\rm HS}^2\|V_\pi\|_{\rm HS}^2
         \le\frac1M\left(\frac{M}{Dd}\right)^2 .
\]
The trivial contribution is $1/M$ for every $y$. With the pointwise density bound we obtain
\[
            \E_y\|u*\delta_y*v\|_2^2
                         \le M^{-1}+2 M^{0.42}d^{-2}.
\]
For $d\le M^{1/2}$ the first estimate is at most $d^{-1.04}$ for large $q$. Indeed after multiplication by $d^{1.04}$ its terms are at most $2^{-0.96}$ and $2M^{-0.07}$ if $d\ge2$. For $M^{1/2}\le d\le M^{0.93}$ the terms in the second estimate after multiplication are at most $M^{-0.0328}$ and $2M^{-0.06}$. Apply Jensen to the negative logarithm. The case $d=1$ is trivial.
\end{proof}

\section{Entropy at intermediate branching sizes}\label{ent}

\begin{prop}\label{flatten}
There are absolute $\delta>0$ and $q_0$ such that for $\min_i q_i\ge q_0$ and all $s\ge1$ every dispersed symmetric probability measure $\xi$ on $K$ with $p=\|\xi\|_2^2>N^{-7/8}$ satisfies
\[
                    \|\xi*\xi\|_2^2\le pN^{-\delta}.
\]
\end{prop}
\begin{proof}
Suppose otherwise and take a sequence $\min_i q_i\to\infty$ with ratio at least $N^{-o(1)}$. By Lemmas~\ref{popular} and \ref{multiplier} we have a set $P$ and a multiplier $Y$, with
\begin{equation}\label{slow}
       |P|\le N^{7/8+o(1)},\quad |P^k|\le |P|N^{o(1)},\quad
               u_P(xH)\le N^{o(1)}\exp(-\beta\ww(J))
\end{equation}
for every fixed $k$ and the cosets of Section~\ref{cosets}. We will derive a contradiction.

Number $I$ from $1$ to $s$. View $P$ as a tree of coordinate prefixes. There is $A\subseteq P$ such that every occurring prefix of length $i-1$ has exactly $d_i$ children, and
\[
          |A|=\prod_{i=1}^s d_i
                  \ge |P|\Big/\prod_i(2+2\log_2 M_i)=|P|N^{-o(1)} .
\]
Indeed process levels from the last coordinate to the first. Bin the nonempty prefixes by the dyadic range of their child count and keep the bin carrying the most remaining leaves. Trim every prefix in that bin to its lower dyadic count. Each child at this stage has the same number of descendants, so trimming loses at most a factor two and the bin choice loses at most $1+\log_2 M_i$. The sum of the logarithms of these losses is $o(W)$ uniformly since $\min M_i\to\infty$.

Let $B=\{i:d_i>M_i^{0.93}\}$ and $C=I\setminus B$. Take independent uniform $X,X'$ in $A$, independent of $Y$. For fixed $y$ in the support of $Y$, the chain rule for $Z=X y X'$ gives
\[
        \ent(Z)\ge
             \sum_i\ent(X_i y_i X'_i\mid X_{<i},X'_{<i}).
\]
The two prefixes determine the prefix of $Z$, so conditioning on them can only decrease entropy.

Conditional on any occurring pair of prefixes, $X_i,X'_i$ are independent uniform on sets of size $d_i$. Average over $Y$. Except on a set in $C$ of weight $o(W)$ we may use the gain of Lemma~\ref{collision}. For every other coordinate use the baseline $\log d_i$. Only the $i$-th marginal of $Y$ occurs in the $i$-th estimate. Thus
\[
   \log |P^{h_0+2}|
       \ge\log |A|+0.04\sum_{i\in C}\log d_i-o(\log N).
\]
By \eqref{slow} this implies
\begin{equation}\label{big}
       \sum_{i\in C}\log d_i=o(\log N),\qquad
                       |P|\le \exp(\ww(B))N^{o(1)} .
\end{equation}

\pp{Projection to the large branches}
Projection $\pi_B$ maps $P^3$ onto $K_B=\prod_{i\in B} G_i$. To see this, choose three elements of $A$ one coordinate at a time. At $i\in C$ extend all three prefixes arbitrarily. At $i\in B$ the three allowed sets have product all of $G_i$ by quasirandom mixing, since
\[
               d_i^3>M_i^{2.79}>M_i^3/D_i .
\]
Here $D_i$ is the minimum nontrivial degree in $G_i$. For completeness, if $U,V,W\subseteq G$ have $|U||V||W|>M^3/D$, the convolution of their indicators is everywhere positive. On the orthogonal complement of constants the operator of convolution by $\one_V$ has norm at most $(M|V|/D)^{1/2}$ by Plancherel. The pointwise error from the constant term $|U||V||W|/M$ in the triple convolution is therefore at most $(M|U||V||W|/D)^{1/2}$ by Cauchy--Schwarz. This proves the mixing assertion.

Surjectivity and \eqref{slow} give $\exp(\ww(B))\le|P^3|\le N^{7/8+o(1)}$, hence $\ww(C)\ge W/10$ along this sequence. Fix any section $\sigma:K_B\to P^3$ of $\pi_B$, not assumed to be a homomorphism. The argument also works if $B$ is empty, when the source is the trivial group.

\pp{Elements in the kernel}
Put $\kappa=10^{-3}$. If there is $z\in P^9$ in the kernel of $\pi_B$ with nonidentity positions of weight at least $\kappa W$, the elements $xzx^{-1}$ for $x\in P$ give many members of that kernel in $P^{11}$. Indeed fibers lie in cosets of the centralizer of $z$, of the first kind. By \eqref{slow} the number of such conjugates is at least $N^{\beta\kappa-o(1)}$. Multiply them by each of the $\exp(\ww(B))$ distinct lifts under $\sigma$. The resulting elements of $P^{14}$ are all distinct, contradicting \eqref{big} and \eqref{slow}. Hence every such $z$ in $P^9$ has support of weight less than $\kappa W$.

\pp{Correcting approximate homomorphisms}
We record an elementary observation for a function $f:F\to G$ on a finite group $F$. Let
\[
       e=\Pr_{x,y}[f(xy)\ne f(x)f(y)],\qquad
       D_x(y)=f(xy)f(y)^{-1},
\]
using independent uniform inputs. If $e\le1/20$, there is a homomorphism $\phi:F\to G$ such that for \emph{every} $x$,
\begin{equation}\label{repair}
                       \Pr_y[D_x(y)=\phi(x)]\ge1-2e .
\end{equation}
Indeed for fixed $x$ and uniform independent $y,z$, the identities for $(xy,z)$ and $(y,z)$ both hold except with probability at most $2e$. They imply $D_x(yz)=D_x(y)$. Since $y,yz$ are independent uniform, a most frequent value $\phi(x)$ has mass at least $1-2e$. For any $x,y$, use
\[
                         D_{xy}(z)=D_x(yz)D_y(z)
\]
and choose $z$ where all three values agree with their respective most frequent values. This is possible since $6e<1$. It proves multiplicativity.

For $j\in C$ apply this test to $f_j(u)=\sigma(u)_j$, with $F=K_B$, taking target $G_j$. Write $e_j$ for the corresponding defect. For each $u,v\in F$,
\[
                  \sigma(uv)^{-1}\sigma(u)\sigma(v)
                       \in P^9\cap\ker\pi_B .
\]
Consequently $\sum_{j\in C} (\log M_j)e_j\le\kappa W$. The indices with $e_j>1/20$ have weight at most $20\kappa W$. On all others fix the homomorphisms $\phi_j$ from \eqref{repair}.

Now take any $x\in P$ and put $u=\pi_B(x)$. For every $v\in F$,
\[
                    \sigma(uv)^{-1}x\sigma(v)\in P^7\cap\ker\pi_B.
\]
Since $1\in P$, this element has support of weight less than $\kappa W$. In particular $x_j=f_j(uv)f_j(v)^{-1}$ except on a set in $C$ of weight at most $\kappa W$. Averaging over $v$ and applying \eqref{repair}, the weight of good positions where $x_j\ne\phi_j(u)$ is at most $\kappa W/0.9\le2\kappa W$.

Thus each $x\in P$ satisfies the prescribed equations $x_j=\phi_j(u)$ on a subset of $C$ of weight at least $\ww(C)-22\kappa W\ge W/20$. Those $\phi_j$ with proper image give membership conditions of the first kind. Every surjective $\phi_j$ uses a single isomorphic coordinate in $B$, giving an equation of the second kind. Retain one kind on some $J$ of weight at least $W/40$. For each choice of $J$ the conditions are fixed. Summing \eqref{slow} over the possible subsets gives
\[
                  1\le 2^s N^{o(1)}\exp(-\beta W/40)=o(1).
\]
This contradiction proves Proposition~\ref{flatten}.
\end{proof}

\section{Irreducible supports}

\begin{proof}[Proof of Theorem~\ref{szmain}]
Fix a pair satisfying Proposition~\ref{random}. Each projected measure $\mu_I^{*l}$ is symmetric and dispersed. Proposition~\ref{flatten} and monotonicity of the squared norm under convolution give a fixed integer $j_0$ independent of $p,Q,I$ such that
\[
           \|\mu_I^{*L}\|_2^2\le N^{-7/8},\qquad
                        L=2^{j_0}l\le C\log N .
\]
Indeed we start at squared norm at most one, and each squaring above the threshold gains a factor $N^{-\delta}$. Here $l=\lceil20 W\rceil$.

In each nonempty finite projection every nontrivial irreducible representation is a tensor product, with a nonempty support $I$ of nontrivial factors. It is the pullback of an irreducible representation $\pi$ of $K=\prod_{i\in I}G_i$ of dimension at least $\prod_i D_i\ge N^{0.29}$. Thus
\[
  \|\pi(\mu_I)\|_{\mathrm{op}}^{2L}
     \le\|\pi(\mu_I)^L\|_{\rm HS}^2
     \le \frac{N}{\prod_i D_i}\|\mu_I^{*L}\|_2^2
     \le N^{1-0.29-7/8}.
\]
The first inequality uses self-adjointness, the second Plancherel. The exponent is strictly negative, and $L\le C\log N$. This bounds the absolute operator norm away from one by an absolute constant. The gap implies generation, since a proper generated subgroup would have a nonconstant fixed vector in the regular representation. Generating every finite projection is equivalent to topological generation.
\end{proof}

\pp{Application}
For all large $q$ we have an expanding list of length four in $G^{\lfloor q^{1/100}\rfloor}$. For large $q$ this exponent is at least $q^{1/200}$, so Theorem 1.6 of [LS] gives the passage to $G^q$ in a bounded number of squarings. For the finitely many smaller $q$, use all of $G^q$ directly. In the projective linear case one may lift to special linear groups by the perfect central extension argument in Part I. The scalar argument of Part I then treats arbitrary powers at linear cost in $1+\log_q m$ with a uniform gap.

\pp{Fixed characteristic}
In either family take just one copy per field. For a sufficiently large absolute $Q$, a choice with the simultaneous gap exists by the theorem. The finitely many possible smaller fields have a bounded product with absolute size bound. A list consisting of its entire group gives gap one there. Use it and the tail tuple supported separately, repeating as necessary to give each a constant share of the total weight. The projections onto the two invariant spaces commute, so the joint gap stays absolute. This works uniformly in the chosen prime, though the tuples can depend on it.

\section*{Sources and provenance}

[G] M.~Giudici, \href{https://arxiv.org/pdf/math/0703685\#page=3}{\emph{Maximal subgroups of almost simple groups with socle $\PSL(2,q)$}}, Sections 1--2, in particular Theorems 2.1--2.2 for Dickson's classification.

[PS] L.~Pyber and E.~Szab\'o, \href{https://arxiv.org/pdf/1005.1858\#page=2}{\emph{Growth in finite simple groups of Lie type of bounded rank}}, Theorem 4.

[BGT] E.~Breuillard, B.~Green and T.~Tao, \href{https://arxiv.org/pdf/1005.0782}{\emph{Suzuki groups as expanders}}. We use Theorems 2.1--2.2, Lemmas 3.2, 3.4 and 4.2--4.3, and the degree calculation in Appendix B. The no-short-law lemma concerns nonidentity free words.

[DJ] M.~Downs and G.~A.~Jones, \href{https://arxiv.org/pdf/1404.5470\#page=4}{\emph{The M\"obius function of the Suzuki groups, with applications to enumeration}}, Sections 2.1--2.2.

[SZ] A.~Lubotzky and Y.~Shomroni, \href{https://hexagonmath.org/pdf/2611.00943v1}{\emph{Expansion in powers of Suzuki groups}}, Hexagon 2611.00943v1. Its \href{https://hexagonmath.org/2611.00943v1}{work page} flags the absence of human verification. We draw on its proof strategy, including the earlier work it describes of Bourgain--Gamburd, Varj\'u and \href{https://arxiv.org/abs/1908.07014}{Longo--Salehi Golsefidy}. The estimates needed here are given above or referenced to the single-group literature.

[LS] A.~Lubotzky and Y.~Shomroni, \href{https://arxiv.org/pdf/2611.21492\#page=3}{\emph{Expansion in powers of simple groups of Lie type}}, Conjecture 1.4 and Theorem 1.6.

\end{document}